\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage[margin=1.15in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{booktabs,array}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage[capitalise,nameinlink,nosort]{cleveref}

\newcounter{thmctr}[section]
\renewcommand{\thethmctr}{\thesection.\arabic{thmctr}}
\newcommand{\sharednumber}[1]{%
  \expandafter\renewcommand\csname the#1\endcsname{\thethmctr}%
  \AddToHook{env/#1/before}{\stepcounter{thmctr}}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}

\theoremstyle{definition}
\newtheorem{definition}{Definition}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\newtheorem*{theorem*}{Theorem}
\theoremstyle{plain}
\newtheorem{complemma}{Computational Lemma}
\crefname{complemma}{Computational Lemma}{Computational Lemmas}
\crefname{assumption}{Hypothesis}{Hypotheses}
\sharednumber{theorem}\sharednumber{lemma}\sharednumber{proposition}\sharednumber{corollary}
\sharednumber{claim}\sharednumber{definition}\sharednumber{assumption}\sharednumber{remark}
\sharednumber{example}\sharednumber{complemma}

\newcommand{\cF}{\mathcal{F}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\Bern}{\mathrm{Bern}}
\newcommand{\mix}{\mathrm{mix}}

\newcommand{\bh}{\bar h}
\newcommand{\pos}[1]{\left(#1\right)_+}
\newcommand{\elin}{e_{\mathrm{lin}}}
\newcommand{\epsd}{e_{\mathrm{psd}}}
\DeclareMathOperator{\supp}{supp}

\newcommand{\crtL}{\mathsf{Lfl}}
\newcommand{\crtcs}{\mathsf{cs}}
\newcommand{\crtgt}{\mathsf{gt}}
\newcommand{\crtchi}{\mathsf{chi}}

\newcommand{\plim}{p_{\lim}}
\newcommand{\cw}{c_{\mathrm{w}}}
\newcommand{\thw}{\theta_{\mathrm{w}}}   
\newcommand{\lamw}{\lambda_{\mathrm{w}}} 
\newcommand{\cstar}{c^{*}}               
\newcommand{\Hmax}{H_{\max}}
\newcommand{\Hc}{H_c}
\newcommand{\Lf}{L_{\mathrm{fl}}}

\title[Beyond the single-coordinate ceiling for union-closed families]{A lower bound beyond the
single-coordinate ceiling for the union-closed sets conjecture}
\author[H. Chen]{Huaiyu Chen}
\address{School of Computer Science, Hangzhou Dianzi University, Hangzhou, China}
\email{huaiyuchen996@gmail.com}
\thanks{Corresponding author: Huaiyu Chen, \texttt{huaiyuchen996@gmail.com}.}
\author[Y. Zhang]{Yaowen Zhang}
\address{School of Computer Science and Technology, Zhejiang Gongshang University, Hangzhou, China}
\email{orionwen5@gmail.com}
\date{December 2026}

\begin{document}

\begin{abstract}
  We prove that every union-closed family of at least two finite sets has an element contained in at
  least $0.38318$ of its members. The constant exceeds $1-h(1/\sqrt2)/\sqrt2\approx0.383099$, which
  Moffat showed to be the limit of every single-coordinate entropy certificate whose coupling classes
  contain product laws. (Larger constants have since been announced in unrefereed preprints; the
  proof here does not depend on them.) The argument combines Gilmer's entropy method with a weighted
  conditional-entropy inequality applied to the conditional fibres of the family, a threshold-greedy
  choice of high-entropy coordinates, and a linear system indexed by the number $N$ of such
  coordinates, which we show is infeasible for every $N$ by explicit dual certificates. The proof
  reduces to finitely many explicit inequalities, which are verified by interval arithmetic. The whole
  argument has in addition been checked in the Lean proof assistant.
\end{abstract}

\maketitle
\raggedbottom
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}

\subsection{The union-closed sets conjecture}

A family $\cF$ of finite sets is \emph{union-closed} if $A\cup B\in\cF$ whenever $A,B\in\cF$.
Frankl's conjecture (1979) asserts that every finite union-closed family containing a nonempty set
has an element that belongs to at least half of its members; see the survey of Bruhn and
Schaudt~\cite{BruhnSchaudt2015}. Writing $c_{\mathrm{UC}}$ for the largest constant such that every
such family has an element in at least a $c_{\mathrm{UC}}$ fraction of its members, the conjecture is
$c_{\mathrm{UC}}=1/2$, and the family $\{\emptyset,\{1\}\}$ shows $c_{\mathrm{UC}}\le 1/2$.

For four decades no positive constant lower bound was known. In 2022 Gilmer~\cite{Gilmer2022}
introduced an entropy argument giving $c_{\mathrm{UC}}\ge 0.01$. Within days Alweiss, Huang and
Sellke~\cite{AHS2022}, Chase and Lovett~\cite{ChaseLovett2022}, Sawin~\cite{Sawin2022} and
Pebody~\cite{Pebody2022} sharpened the argument to $(3-\sqrt5)/2=0.381966\ldots$, which Chase and
Lovett showed to be optimal for an approximate version of the conjecture. Sawin showed that coupling
the two random sets in Gilmer's argument, instead of taking them independent, gives a strict
improvement, without computing the constant. Yu~\cite{Yu2023} made Sawin's bound computable and
evaluated it numerically as about $0.38234$. Cambie~\cite{Cambie2022} determined the best constant
of Sawin's approach, $0.3823455\ldots$, with a verification that is in part numerical.
Liu~\cite{Liu2023} introduced conditionally i.i.d.\ couplings. He proved that $0.3823455\ldots$ can
be strictly improved, and obtained $0.382709\ldots$ subject to two numerically verified hypotheses.

In 2026 the constant was pushed to the limit of these \emph{single-coordinate} (``single-letter'')
arguments and then beyond it:
\begin{itemize}[leftmargin=*]
  \item Jiang~\cite{Jiang2026} gave a computer-assisted proof of $c_{\mathrm{UC}}\ge 0.38288525$.
  \item Moffat~\cite{Moffat2026} determined the ceilings of the single-letter framework: every
  single-letter certificate whose coupling classes contain product laws certifies at most
  $1-h(1/\sqrt2)/\sqrt2=0.383099\ldots$, and every certificate built on the i.i.d.\ protocol whose
  other classes admit ``component hiding'' certifies at most $0.382885260\ldots$.
  \item Costa and Sadhu~\cite{CostaSadhu2026} proved Liu's threshold $0.382709\ldots$, replacing
  his numerical hypotheses by computations in interval arithmetic. They then proved $c_{\mathrm{UC}}\ge 0.3828852549667978$ within Liu's framework, and
  showed that their inequality cannot give more than
  $\cstar=0.3828852599667\ldots$.
  \item Sadhu and Ursin~\cite{SadhuUrsin2026} (not refereed) used the union-closedness of conditional
  fibres, coordinate orders sharing the same high-entropy coordinates, a covariance estimate and an
  average over subsets of coordinates to claim $\cstar+9.2\cdot10^{-5}$.
  \item Building on that framework, Canli and the AI research agents of Quantavane~\cite{Quantavane2026}
  announced a sequence of computer-assisted bounds, the last being
  $\cstar+3.65\cdot10^{-4}=0.38325\ldots$ (22 November 2026; not refereed).
  \item In early December 2026 two further preprints were posted on Hexagon (not refereed):
  Peng~\cite{Peng2026} claims $c_{\mathrm{UC}}>0.384521$, and Astronage~\cite{Astronage2026} claims
  $c_{\mathrm{UC}}>770181/2000000=0.3850905$. Both pages label the text as primarily AI-generated;
  Peng's states that no part of the contribution has been checked and understood by a human, and
  Astronage's that no human has checked the mathematics. Both come with partial Lean formalisations.
  We have not examined either argument, and the present paper does not use them.
\end{itemize}

\subsection{Main result}

\begin{theorem}\label{thm:main}
  Let $n\ge1$ and let $\cF$ be a union-closed family of subsets of $[n]$ with $|\cF|\ge2$. Then there is
  $i\in[n]$ with
  \[
    \frac{|\{A\in\cF: i\in A\}|}{|\cF|}\;>\; \frac{19159}{50000}=0.38318 .
  \]
\end{theorem}

The constant is beyond Moffat's single-letter ceiling $0.383099\ldots$, though below the bounds
announced in~\cite{Quantavane2026,Peng2026,Astronage2026}. The argument differs from those of~\cite{SadhuUrsin2026,
Quantavane2026} in its main steps (\cref{subsec:relation}); we have not studied how it relates to
those of~\cite{Peng2026,Astronage2026}. The proof is written out in full here: every step is either
proved in the text or reduced to an explicit finite computation, and the computer-assisted part
consists of four explicitly stated families of finite inequalities (\cref{sec:verification}).

\subsection{Overview of the proof}\label{subsec:overview}

Let $A$ be uniform on $\cF$, viewed as a random vector in $\{0,1\}^n$, and suppose that every
frequency $p_i=\Pr[A_i=1]$ is at most $\plim$. We derive a contradiction in five steps.

\begin{enumerate}[label=(\roman*),leftmargin=*]
  \item \emph{Gilmer's inequality with two couplings.} If $B$ is a second random member of $\cF$
  with the same law, coupled with $A$ in any way, then $A\vee B\in\cF$ and hence
  $H(A\vee B)\le\log_2|\cF|=H(A)$. Generating $(A,B)$ coordinate by coordinate and conditioning on
  the prefixes bounds $H(A\vee B)$ from below by a sum, over the coordinates, of integrals against the
  joint law of the two conditional probabilities $\Pr[A_k=1\mid A_{<k}]$ and
  $\Pr[B_k=1\mid B_{<k}]$ (\cref{lem:coupling}). We use the independent coupling and a causal mixture
  $\mix(\theta)$, which at each coordinate couples the two bits comonotonically with probability
  $\theta$ and independently otherwise (\cref{sec:couplings}); $J_{\theta,k}$ denotes the resulting
  joint law at coordinate $k$. Besides its marginals $\mu_k$, the only
  property of $J_{\theta,k}$ that we use is $J_{\theta,k}\succeq\mu_k\otimes\mu_k$ in the Loewner order
  (\cref{lem:loewner}).

  \item \emph{A weighted inequality for every union-closed family.} Combining~(i) for two values of
  $\theta$ with one computer-verified inequality in two variables (\cref{clem:F}) gives, for every
  nonempty union-closed $\cG$ with $Y\sim\Unif(\cG)$ and every order of the coordinates,
  $\sum_jp_j\,H(Y_j\mid Y_{<j})\ge\cw\,H(Y)$ with $\cw=0.382885259$, just below $\cstar$
  (\cref{thm:weighted}). On its own this proves only the constant $\cw$. What matters is that it holds
  for every union-closed family and every order, and therefore for every conditional fibre $\cF_a$
  of $\cF$, which is again union-closed (\cref{lem:fibre-closed}).

  \item \emph{The active set and constraints across steps.} A threshold-greedy procedure selects a
  set $T$ of $N$ coordinates, each adding more than $\delta=3/10$ to the entropy, such that every
  remaining coordinate has conditional entropy at most $\delta$ given $A_T$. Ordering $T$ uniformly
  at random, we record the average entropy $h_k$ of the $(k+1)$-st coordinate, the part $q_k$ of it
  carried by conditional probabilities above $t_0=83/250$, weighted by their excess over $t_0$, the
  excess $r_k$ of $h_k$ over
  $\Hc=21/25$, and the normalised entropy $B$ outside $T$ (\cref{sec:active}). Two inequalities
  relate different steps. The random-subset inequality (\cref{thm:nwf}) follows from the greedy
  choice and submodularity. The fibre inequality (\cref{thm:fibre}) follows from~(ii) applied to the
  fibres, and bounds $q_k$ from below by a multiple of the average entropy of this and the later steps,
  minus a multiple of $B$.

  \item \emph{One-step surpluses.} With weights $\lambda=209/250$ and $1-\lambda$, the two
  inequalities of~(i) say that the one-step surpluses $\cE(\mu_k,J_{\theta,k})$ along any order sum
  to at most $0$ (\cref{lem:surplus-sum}). A single surplus may be negative, but only slightly. Four
  certificates on a grid of $45$ points (\cref{clem:certs}) and a lifting lemma (\cref{lem:lift})
  show that the loss of one step is at most $\Lf H(\mu)$ with $\Lf\approx6.6\cdot10^{-4}$, and that
  there is a definite gain when $\mu$ has mass above $t_0$, when $H(\mu)>\Hc$, or when
  $H(\mu)\le\delta$. Summing these bounds along random orders of $T$ followed by the remaining
  coordinates gives two more linear inequalities (\cref{lem:sumAB}).

  \item \emph{Infeasibility for every $N$.} By~(iii) and~(iv), the vector $(h,q,r,B)$ lies in an
  explicit polyhedron $\cP_N\subseteq\R^{3N+1}$ (\cref{cor:PN}); the case $N=0$ is excluded directly
  (\cref{lem:N0}). We show $\cP_N=\emptyset$ for every $N\ge1$ by weak duality: with exact rational
  dual certificates for $N\le1299$ (\cref{clem:finiteN}), and for $N\ge1300$ with a single
  continuous family of multipliers, discretised for each $N$, whose validity reduces to finitely
  many one-dimensional inequalities (\cref{clem:tail,prop:tail}).
\end{enumerate}

Steps~(i), (ii) and~(iv) treat one coordinate at a time, and by themselves they cannot go beyond the
single-letter limit. The gain comes from step~(iii), which relates different steps of the order to
one another (\cref{subsec:ceiling}).

\subsection{Why the single-letter ceiling does not apply}\label{subsec:ceiling}

Since \cref{thm:main} exceeds the ceiling $1-h(1/\sqrt2)/\sqrt2$ of~\cite{Moffat2026}, we explain
which part of the argument lies outside the framework to which that ceiling applies.

In the terminology of~\cite[Section~2]{Moffat2026}, a single-letter certificate consists of
protocols, which generate the second random set coordinate by coordinate; for each protocol a
\emph{class}, a set of self-couplings of a law $\mu$ on $[0,1]$ that is guaranteed to contain the joint
law of the two conditional probabilities at every coordinate; and the inequality~(3)
of~\cite{Moffat2026}, which must hold for \emph{every} law $\mu$ obeying the frequency constraint.
The proof applies this inequality at each coordinate separately and adds the results. Moffat's
product ceiling~\cite[Theorem~3.1]{Moffat2026} states that if every class contains the product law
$\mu\otimes\mu$, then this inequality fails for every constant above $0.3830993\ldots$. In our notation, where
$\mu$ is the law of the conditional probability that a coordinate is \emph{present}, the witness is
the two-point law $\mu_p=p\,\delta_{x^*}+(1-p)\,\delta_1$ with $x^*=1-1/\sqrt2$, coupled by the product
law.

The local part of our argument is single-letter in exactly this sense. \Cref{lem:surplus-sum} is
the summation step of such a certificate, with two protocols (the independent one and the mixture
$\mix(\theta)$), and the class used for $\mix(\theta)$ consists of all self-couplings $J$ of $\mu$ with
$J\succeq\mu\otimes\mu$, which contains $\mu\otimes\mu$. By Moffat's theorem, no inequality of the
form $\cE(\mu,J)\ge\varepsilon H(\mu)$ with $\varepsilon>0$ can hold for all admissible pairs at our
frequency bound $\plim$, and indeed the per-step bound (B1) of \cref{lem:lift} allows a loss
$\Lf H(\mu)$. Concretely, when $\sqrt2(1-\plim)\le p<h(x^*)$, the law $\mu_p$ has mean at most $\plim$
and $\cE(\mu_p,\mu_p\otimes\mu_p)<0$. Likewise, \cref{thm:weighted} on its own reaches only the
single-letter value $\cstar$ (\cref{rem:diagonal}).

What is not single-letter is the way the steps are combined. The argument is phrased in terms of
averages $h_k,q_k,r_k$ of functionals of the step laws $\mu_{\pi,k}$ along random orders of the active
set, and two families of constraints relate different steps to one another. Both are derived from
the family $\cF$ as a whole, not from a single coordinate:
\begin{itemize}[leftmargin=*]
  \item The fibre inequality \cref{thm:fibre} uses the closure hypothesis a second time, for the
  conditional fibres $\cF_a$ (\cref{lem:fibre-closed}). It bounds the quantity $q_k$, the mass that the step law
  at position $k+1$ carries above $t_0$ weighted by the excess over $t_0$, from below by a multiple of
  the average entropy of this and all later steps, minus a multiple of the entropy $NB$ outside the
  active set.
  \item The random-subset inequality \cref{thm:nwf} comes from the greedy choice of the active set and
  the submodularity of entropy. It prevents the entropy from concentrating at the start of the
  order, where the fibre inequality is weakest.
\end{itemize}
In a single-letter certificate the adversary may present the same bad law at every coordinate. The
fibre inequality forbids this unless much entropy lies outside the active set, and the steps
outside the active set have low entropy and hence a positive surplus by (B3). For example, suppose
every step law of the active set is $\mu_p$ as above. Since the function $\psi(x)=\pos{x-t_0}h(x)$ that defines $q_k$ vanishes at $x^*<t_0$ and at $1$,
all $q_k$ are $0$, and all $h_k$ equal $H(\mu_p)=p\,h(x^*)\approx0.7611$. The fibre inequality with
$k=0$ then forces $B\ge(\cw-t_0)H(\mu_p)/(1-\cw)\approx0.063$, whereas inequality~\eqref{eq:sumA} of \cref{lem:sumAB} forces
$B\le\Lf H(\mu_p)/g_t\approx0.033$. The final contradiction (\cref{sec:infeasibility}) is in the
same spirit: it is the infeasibility of the linear system $\cP_N$ for the whole profile
$(h_k,q_k,r_k)_{k<N}$ and $B$, not a bound for any one coordinate.

Moffat names, as one way past his ceilings, ``an argument that is not
single-letter''~\cite[Section~7]{Moffat2026}; his example uses the closure hypothesis through a
divergence term added to Gilmer's inequality. The argument here is not single-letter in a different
way, through the fibres, as is that of~\cite{SadhuUrsin2026}, which first used fibres in this way
(\cref{subsec:relation}). Moffat's theorem is not contradicted: it concerns certificates of
the form~(3) of~\cite{Moffat2026}, and our per-step bounds are consistent with it.

\subsection{Relation to Sadhu--Ursin and Quantavane}\label{subsec:relation}

Sadhu and Ursin~\cite{SadhuUrsin2026} were the first to go beyond $\cstar$, proving the bound
$\cstar+9.2\cdot10^{-5}\approx0.382977$. Their gain beyond $\cstar$ comes from three global
ingredients: the union-closedness of the conditional fibres of $\cF$, to which the local inequality is
applied~\cite[Lemma~3.1]{SadhuUrsin2026}; a peeling procedure that produces a class of coordinate
orders in which the same coordinates carry high conditional entropy~\cite[Section~3]{SadhuUrsin2026};
and an average over random subsets of these coordinates~\cite[Section~6]{SadhuUrsin2026}. The same
three ideas appear in the present paper: fibres in \cref{lem:fibre-closed} and \cref{thm:fibre}, orders
that put a fixed high-entropy set first in \cref{sec:active}, and averages over random subsets and
random orders in \cref{thm:nwf}. We found these tools independently of~\cite{SadhuUrsin2026}, but
their preprint appeared first, and the credit for introducing them to the problem is theirs.

The remaining steps are different. The local input of~\cite{SadhuUrsin2026} is the
independent-plus-rank-one product inequality of Costa and Sadhu~\cite{CostaSadhu2026}, taken at its
contact point; a covariance estimate then converts their fibre inequalities into a scalar
inequality. Here the local input is the weighted inequality
\cref{thm:weighted}, proved for every union-closed family and every order from a mixture of the
comonotone and the independent coupling, which is a conditionally i.i.d.\ protocol in the sense of
Liu (\cref{rem:mix-liu}), via the Loewner order (\cref{sec:couplings,sec:weighted}).
Our active set is selected by a forward greedy procedure with a threshold, and its maximality enters
the random-subset inequality \cref{thm:nwf} through a submodularity argument. The fibre inequality is
truncated at a level $t_0$ (\cref{thm:fibre}), the one-step surpluses are bounded by four
finite-dimensional certificates (\cref{sec:certificates}), and instead of a single scalar inequality
we obtain a linear system $\cP_N$ for each size $N$ of the active set, which is refuted by explicit
dual certificates for $N\le1299$ and by an analytic family for all $N\ge1300$
(\cref{sec:linear,sec:infeasibility}). Our constant is $\cstar+2.947\cdot10^{-4}$.

Quantavane~\cite{Quantavane2026} builds on~\cite{SadhuUrsin2026}: it re-proves and uses its local
quantities, its fibre inequality, its peeling into compatible orders and its subset profile, and
adds new estimates for the high- and low-entropy coordinates, certified by rational dual certificates
for a linear program over laws. Its last version announces $\cstar+3.65\cdot10^{-4}\approx0.38325$,
which is larger than our constant, as are the claims of~\cite{Peng2026,Astronage2026}. The argument
of the present paper does not depend on any of them.

\subsection{Computer assistance}

The proof reduces \cref{thm:main} to four kinds of explicit finite statements
(\cref{sec:verification}): positivity of one function of two variables on a square
(\cref{clem:F}); eight pointwise inequalities on $[0,1]^2$ and eight positive semidefinite
$45\times45$ matrices (\cref{clem:certs}); finitely many one-dimensional inequalities for $N\ge1300$
(\cref{clem:tail}); and $1299$ rational dual certificates (\cref{clem:finiteN}). Everything else is
proved in the text. The computations, and the rest of the argument, have also been checked in the Lean
proof assistant~\cite{Lean4} with Mathlib~\cite{Mathlib}; the code is available (Appendix~\ref{app:data}).

\subsection*{Use of AI}
The mathematical argument of this paper, that is, the proof strategy, the theorems and their proofs,
and the certificates, was developed entirely with the AI systems Gemini~4 Neon (Google) and Codex
(OpenAI). The Lean formalisation and the writing of this paper were carried out entirely with Claude
Opus~5.5, Claude Sonnet~5.5 and Claude Code (Anthropic). The correctness of the result does not rest
on these systems: every step is proved in the text, the computations can be reproduced from the
accompanying files, and the complete argument has been verified in Lean. The authors take full
responsibility for the content of the paper.

\subsection{Organisation}
\Cref{sec:prelim} fixes notation. \Cref{sec:couplings} constructs the couplings and proves the
Loewner monotonicity. \Cref{sec:weighted} proves the weighted inequality. \Cref{sec:active} introduces
the active set and the per-step quantities. \Cref{sec:certificates} states the certificates and the
lifting lemma. \Cref{sec:linear} derives the linear system $\cP_N$, and \cref{sec:infeasibility}
proves that it is infeasible for every $N$. \Cref{sec:proof} assembles the proof of
\cref{thm:main}. \Cref{sec:verification} describes the computations, and \cref{sec:discussion}
discusses limits of the method. The appendices list the constants, the elementary estimates near the boundary, and the data and
code.

\section{Preliminaries}\label{sec:prelim}

\subsection{Entropy}
Logarithms are to base $2$ unless written $\ln$. For a random variable $X$ with finite range,
$H(X)=-\sum_x\Pr[X=x]\log_2\Pr[X=x]$, and $H(X\mid Y)=H(X,Y)-H(Y)$. We use the following standard
facts: the chain rule $H(X_1,\dots,X_m)=\sum_{j}H(X_j\mid X_1,\dots,X_{j-1})$; conditioning does not
increase entropy, $H(X\mid Y,Z)\le H(X\mid Y)$; if $X$ takes values in a finite set $S$ then
$H(X)\le\log_2|S|$, with equality for the uniform law; and if $Z$ is a function of $Y$ then
$H(X\mid Y)\le H(X\mid Z)$.

The binary entropy function is
\[
  h(t)=-t\log_2t-(1-t)\log_2(1-t)\qquad(t\in[0,1]),\qquad h(0)=h(1)=0 .
\]
It is continuous, concave and symmetric about $1/2$, increasing on $[0,1/2]$, and $h(1/2)=1$. If $X$
is a $\{0,1\}$-valued random variable and $Y$ any random variable with finite range, then
$H(X\mid Y)=\E\,h\bigl(\Pr[X=1\mid Y]\bigr)$.

\subsection{Families as random vectors}
We identify a subset of $[n]$ with its indicator vector in $\{0,1\}^n$, so that union becomes the
coordinatewise maximum $\vee$. For a finite nonempty family $\cF\subseteq\{0,1\}^n$ let
$A=(A_1,\dots,A_n)$ be uniformly distributed on $\cF$, and let $p_i=\Pr[A_i=1]$ be the
\emph{frequency} of $i$. For $S\subseteq[n]$ we write $A_S=(A_i)_{i\in S}$.

For $S\subseteq[n]$ and $j\notin S$ the \emph{conditional probability}
$X_{j\mid S}=\Pr[A_j=1\mid A_S]$ is a random variable with values in $[0,1]$, a function of $A_S$.
Its law $\mu_{j\mid S}$ is a finitely supported probability measure on $[0,1]$, and by the tower
property and the last fact above,
\begin{equation}\label{eq:moments}
  \int x\,d\mu_{j\mid S}(x)=p_j,\qquad \int h\,d\mu_{j\mid S}=H(A_j\mid A_S).
\end{equation}
All measures on $[0,1]$ and $[0,1]^2$ in this paper are finitely supported, so integrals are finite
sums and Fubini's theorem is trivial.

\begin{lemma}[fibres]\label{lem:fibre-closed}
  Let $\cF\subseteq\{0,1\}^n$ be union-closed, $S\subseteq[n]$, and $a\in\{0,1\}^S$ with
  $\Pr[A_S=a]>0$. Then the fibre
  \[
    \cF_a=\bigl\{y\in\{0,1\}^{[n]\setminus S}:(a,y)\in\cF\bigr\}
  \]
  is a nonempty union-closed family, and the conditional law of $A_{[n]\setminus S}$ given $A_S=a$
  is the uniform law on $\cF_a$.
\end{lemma}

\begin{proof}
  $\cF_a\ne\emptyset$ because $\Pr[A_S=a]>0$. If $y,y'\in\cF_a$ then $(a,y)\vee(a,y')=(a,y\vee y')\in\cF$,
  so $y\vee y'\in\cF_a$. Each $y\in\cF_a$ has conditional probability
  $\Pr[A=(a,y)]/\Pr[A_S=a]=(1/|\cF|)/(|\cF_a|/|\cF|)=1/|\cF_a|$.
\end{proof}

\subsection{Loewner order on joint laws}

\begin{definition}\label{def:loewner}
  For finitely supported signed measures $J,J'$ on $[0,1]^2$ we write $J\succeq J'$ if
  \[
    \iint\varphi(x)\varphi(y)\,dJ(x,y)\ \ge\ \iint\varphi(x)\varphi(y)\,dJ'(x,y)
  \]
  for every function $\varphi:[0,1]\to\R$. If $\mu$ is a probability measure on $[0,1]$, then
  $J\succeq\mu\otimes\mu$ means $\iint\varphi(x)\varphi(y)\,dJ\ge\bigl(\int\varphi\,d\mu\bigr)^2$ for
  all $\varphi$.
\end{definition}

Equivalently, if $J-J'=\sum_{a,b}c_{ab}\,\delta_{(z_a,z_b)}$ with distinct points $z_a$, then
$J\succeq J'$ if and only if the matrix $(c_{ab}+c_{ba})/2$ is positive semidefinite.

\subsection{The kernel $K_2$}
Let $u_0(x,y)=x+y-xy=1-(1-x)(1-y)$ and
\[
  K_2(x,y)=h(u_0(x,y))-(1-y)h(x)-(1-x)h(y),\qquad (x,y)\in[0,1]^2 .
\]
This is the defect in Gilmer's inequality for two independent bits: if $X,Y$ are independent
conditional probabilities with laws $\mu,\nu$, then integrating the definition gives
$\iint h(u_0)\,d(\mu\otimes\nu)=(1-\bar y)H(\mu)+(1-\bar x)H(\nu)+\iint K_2\,d(\mu\otimes\nu)$, where
$\bar x,\bar y$ are the means and $H(\mu)=\int h\,d\mu$.

\begin{lemma}\label{lem:K2-series}
  Let $f_m(t)=(1-t)-(1-t)^m$ for $m\ge2$. Then $0\le f_m\le1$ on $[0,1]$ and
  \begin{equation}\label{eq:K2-series}
    K_2(x,y)=-\frac1{\ln2}\sum_{m\ge2}\frac{f_m(x)f_m(y)}{m(m-1)}\qquad\text{for all }(x,y)\in[0,1]^2,
  \end{equation}
  the series converging absolutely and uniformly. In particular $K_2\le0$. Moreover, if $J,J'$ are
  finitely supported measures on $[0,1]^2$ with $J\succeq J'$, then
  \[
    \iint K_2\,dJ\ \le\ \iint K_2\,dJ' .
  \]
\end{lemma}

\begin{proof}
  Since $0\le(1-t)^m\le1-t\le1$, we have $0\le f_m\le1$, so the $m$-th term of~\eqref{eq:K2-series}
  is bounded by $1/(m(m-1))$ and the series converges absolutely and uniformly
  ($\sum_{m\ge2}1/(m(m-1))=1$).

  If $x\in\{0,1\}$ then $f_m(x)=0$ for all $m$, and $K_2(0,y)=h(y)-h(y)=0$,
  $K_2(1,y)=h(1)-(1-y)h(1)=0$; by symmetry the same holds if $y\in\{0,1\}$. So let
  $x,y\in(0,1)$ and put $u=1-x$, $v=1-y$, so that $1-u_0=uv$. Expanding the definitions of $h$,
  \begin{align*}
    (\ln2)K_2(x,y)
    &=-(1-uv)\ln(1-uv)-uv\ln(uv)\\
    &\quad+v\bigl[(1-u)\ln(1-u)+u\ln u\bigr]+u\bigl[(1-v)\ln(1-v)+v\ln v\bigr].
  \end{align*}
  The terms $-uv\ln(uv)+vu\ln u+uv\ln v$ cancel, leaving
  \begin{equation}\label{eq:K2-closed}
    (\ln2)K_2(x,y)=-(1-uv)\ln(1-uv)+v(1-u)\ln(1-u)+u(1-v)\ln(1-v).
  \end{equation}
  For $w\in[0,1)$ the series $-\ln(1-w)=\sum_{k\ge1}w^k/k$ gives
  \begin{equation}\label{eq:g-series}
    -(1-w)\ln(1-w)=\sum_{k\ge1}\frac{w^k}{k}-\sum_{k\ge1}\frac{w^{k+1}}{k}
      =w-\sum_{m\ge2}\frac{w^m}{m(m-1)} .
  \end{equation}
  Substituting $w=uv,u,v$ into~\eqref{eq:K2-closed} and writing $-uv=-\sum_{m\ge2}uv/(m(m-1))$, all
  four series converge absolutely and may be combined termwise:
  \[
    (\ln2)K_2(x,y)=\sum_{m\ge2}\frac{-uv+vu^m+uv^m-u^mv^m}{m(m-1)}
      =-\sum_{m\ge2}\frac{(u-u^m)(v-v^m)}{m(m-1)},
  \]
  which is~\eqref{eq:K2-series} since $f_m(x)=u-u^m$ and $f_m(y)=v-v^m$.

  Finally, let $\sigma=J-J'$, a finitely supported signed measure. As $\sigma$ has finite support,
  integration against $\sigma$ commutes with the convergent series, and
  \[
    \iint K_2\,d\sigma=-\frac1{\ln2}\sum_{m\ge2}\frac1{m(m-1)}\iint f_m(x)f_m(y)\,d\sigma(x,y)\ \le\ 0,
  \]
  because each integral is nonnegative by the definition of $J\succeq J'$ with $\varphi=f_m$.
\end{proof}

We record two consequences of~\eqref{eq:g-series} for later use: for $w\in[0,1)$,
\begin{equation}\label{eq:series-sums}
  \sum_{m\ge2}\frac{w}{m(m-1)}=w,\qquad \sum_{m\ge2}\frac{w^m}{m(m-1)}=w+(1-w)\ln(1-w).
\end{equation}

\section{Couplings of two copies}\label{sec:couplings}

Gilmer's argument compares $A$ with the union $A\vee B$ of two random members of $\cF$. In this section
we fix the coupling of $A$ and $B$ that we use, show that the joint law of the two conditional
probabilities it produces dominates the independent one in the order of \cref{def:loewner}, and
derive the basic inequality~\eqref{eq:coupling}.

Throughout this section $\cF\subseteq\{0,1\}^n$ is finite and nonempty and the coordinates are
processed in the order $1,\dots,n$; any other order is handled by relabelling. For $k\in[n]$ and
$a\in\{0,1\}^{k-1}$ put
\[
  x_k(a)=\Pr[A_k=1\mid A_{<k}=a]\quad\text{if }\Pr[A_{<k}=a]>0,\qquad x_k(a)=0\text{ otherwise},
\]
and let $\mu_k$ be the law of $x_k(A_{<k})$. Thus $\mu_k=\mu_{k\mid[k-1]}$ in the notation of
\cref{sec:prelim}, and $\int h\,d\mu_k=H(A_k\mid A_{<k})$.

\subsection{The causal mixture $\mix(\theta)$}

\begin{definition}\label{def:mix}
  Let $\theta\in[0,1]$, and let $(C_k,U_k,V_k)_{k\le n}$ be independent with $C_k\sim\Bern(\theta)$ and
  $U_k,V_k\sim\Unif[0,1]$. Define $(A_k,B_k)$ recursively for $k=1,\dots,n$: given
  $(A_{<k},B_{<k})=(a,b)$,
  \[
    A_k=\mathbf 1\{U_k<x_k(a)\},\qquad
    B_k=\begin{cases}\mathbf 1\{U_k<x_k(b)\}&\text{if }C_k=1,\\ \mathbf 1\{V_k<x_k(b)\}&\text{if }C_k=0.\end{cases}
  \]
  We write $(A,B)\sim\mix(\theta)$.
\end{definition}

\begin{lemma}\label{lem:mix-basic}
  Let $(A,B)\sim\mix(\theta)$.
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item $A$ and $B$ are both uniformly distributed on $\cF$.
    \item For every $k$ and $(a,b)$ with $\Pr[A_{<k}=a,B_{<k}=b]>0$,
    \[
      \Pr[A_k\vee B_k=1\mid A_{<k}=a,B_{<k}=b]=r_\theta\bigl(x_k(a),x_k(b)\bigr),
    \]
    where $r_\theta(x,y)=\theta\max(x,y)+(1-\theta)u_0(x,y)$.
    \item If $\theta=0$, then $A$ and $B$ are independent.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (a) Conditionally on $(A_{<k},B_{<k})=(a,b)$ we have $\Pr[A_k=1]=\Pr[U_k<x_k(a)]=x_k(a)$, which
  depends on $a$ only. Hence the conditional law of $A_k$ given $(A_{<k},B_{<k})$ is that of $A_k$
  given $A_{<k}$ under $\Unif(\cF)$, and by induction on $k$ the law of $A$ is $\Unif(\cF)$. The same
  argument applies to $B$, since $\Pr[U_k<x_k(b)]=\Pr[V_k<x_k(b)]=x_k(b)$.

  (b) Write $x=x_k(a)$, $y=x_k(b)$. If $C_k=1$ then $A_k\vee B_k=1$ if and only if
  $U_k<\max(x,y)$, an event of probability $\max(x,y)$. If $C_k=0$ the two events $\{U_k<x\}$ and
  $\{V_k<y\}$ are independent and their union has probability $x+y-xy$.

  (c) If $\theta=0$ then $A$ is a function of $(U_k)_k$ and $B$ of $(V_k)_k$.
\end{proof}

\begin{remark}[relation to earlier couplings]\label{rem:mix-liu}
The coupling $\mix(\theta)$ of \cref{def:mix} is not new. At each coordinate it uses, with
probability $\theta$, the comonotone coupling of the two bits and otherwise the independent one. In
the terminology of Liu~\cite{Liu2023} (see also~\cite[Definition~2.1]{Moffat2026}) it is a
\emph{protocol}: the conditional law of $(A_k,B_k)$ given the two prefixes depends only on the two
conditional probabilities $x=x_k(a)$ and $y=x_k(b)$, and
\[
  \Pr[A_k=B_k=0\mid A_{<k}=a,\,B_{<k}=b]=(1-x)(1-y)+\theta\bigl(\min(x,y)-xy\bigr).
\]
This is the protocol of~\cite[Example~4]{Liu2023} (numbering of the arXiv version) with the constant
function $a\equiv\sqrt\theta$, so it is conditionally i.i.d.\ in the sense
of~\cite[Definition~2]{Liu2023}. Liu chooses $a$ to depend on the conditional probability. Costa and
Sadhu~\cite{CostaSadhu2026} instead combine the independent protocol with Liu's Example~5, whose
correction term $f(1-x)f(1-y)$ is a kernel of rank one; the correction term $\theta(\min(x,y)-xy)$ of
$\mix(\theta)$ is not of finite rank. For the class of admissible joint laws, Liu uses the mixtures of
symmetric product laws with marginal $\mu$. We use only the weaker property $J\succeq\mu\otimes\mu$
of \cref{def:loewner}, which every such mixture has and which $\mix(\theta)$ satisfies by
\cref{lem:loewner}. Besides the marginals, it is the only property of the joint laws used in
\cref{sec:weighted,sec:certificates}.
\end{remark}

\subsection{Loewner monotonicity}

For $k\in[n]$ let $J^{(k)}_\theta$ be the $2^{k-1}\times2^{k-1}$ matrix with entries
$J^{(k)}_\theta(a,b)=\Pr[A_{<k}=a,\,B_{<k}=b]$ under $\mix(\theta)$ (for $k=1$ it is the $1\times1$
matrix $(1)$), and let
\[
  J_{\theta,k}=\sum_{a,b}J^{(k)}_\theta(a,b)\,\delta_{(x_k(a),\,x_k(b))}
\]
be the joint law of $(x_k(A_{<k}),x_k(B_{<k}))$. Its two marginals are $\mu_k$ by
\cref{lem:mix-basic}(a), and $J_{0,k}=\mu_k\otimes\mu_k$ by \cref{lem:mix-basic}(c).

\begin{lemma}[Loewner monotonicity]\label{lem:loewner}
  For $0\le\theta_1\le\theta_2\le1$ and every $k\in[n]$, $J^{(k)}_{\theta_2}\succeq J^{(k)}_{\theta_1}\succeq0$
  as matrices. Consequently $J_{\theta,k}\succeq\mu_k\otimes\mu_k$ for every $\theta\in[0,1]$ and every $k$.
\end{lemma}

\begin{proof}
  For $k<n$ index the rows of $J^{(k+1)}_\theta$ by pairs $(\alpha,a)\in\{0,1\}\times\{0,1\}^{k-1}$, where
  $\alpha$ is the value of coordinate $k$. Let $T_\theta$ be the matrix with entries
  \[
    T_\theta\bigl((\alpha,a),(\beta,b)\bigr)=\Pr[A_k=\alpha,\,B_k=\beta\mid A_{<k}=a,\,B_{<k}=b],
  \]
  computed from \cref{def:mix} (it depends only on $x_k(a)$, $x_k(b)$ and $\theta$, so it is defined for
  all $a,b$). Then $J^{(k+1)}_\theta\bigl((\alpha,a),(\beta,b)\bigr)=J^{(k)}_\theta(a,b)\,T_\theta\bigl((\alpha,a),(\beta,b)\bigr)$,
  that is,
  \begin{equation}\label{eq:J-recursion}
    J^{(k+1)}_\theta=\bigl(\mathbf 1_{2\times2}\otimes J^{(k)}_\theta\bigr)\circ T_\theta ,
  \end{equation}
  where $\mathbf 1_{2\times2}$ is the all-ones matrix, $\otimes$ the Kronecker product and $\circ$ the
  entrywise product.

  We claim that $T_{\theta_2}\succeq T_{\theta_1}\succeq0$. For $u\in[0,1]$ let
  $\psi_{(1,a)}(u)=\mathbf 1\{u<x_k(a)\}$ and $\psi_{(0,a)}(u)=\mathbf 1\{u\ge x_k(a)\}$, and let $U$ be uniform
  on $[0,1]$. By \cref{def:mix}, $T_\theta=(1-\theta)T_{\mathrm{ind}}+\theta T_{\mathrm{com}}$ with
  \[
    T_{\mathrm{ind}}\bigl((\alpha,a),(\beta,b)\bigr)=\E\psi_{(\alpha,a)}(U)\;\E\psi_{(\beta,b)}(U),\qquad
    T_{\mathrm{com}}\bigl((\alpha,a),(\beta,b)\bigr)=\E\bigl[\psi_{(\alpha,a)}(U)\psi_{(\beta,b)}(U)\bigr].
  \]
  For a vector $c$ put $Z=\sum_{(\alpha,a)}c_{(\alpha,a)}\psi_{(\alpha,a)}(U)$. Then
  $c^\top T_{\mathrm{ind}}c=(\E Z)^2\ge0$ and $c^\top(T_{\mathrm{com}}-T_{\mathrm{ind}})c=\operatorname{Var}Z\ge0$.
  Hence $T_{\theta_1}\succeq0$ and $T_{\theta_2}-T_{\theta_1}=(\theta_2-\theta_1)(T_{\mathrm{com}}-T_{\mathrm{ind}})\succeq0$.

  Now induct on $k$; the case $k=1$ is trivial. If $J^{(k)}_{\theta_2}\succeq J^{(k)}_{\theta_1}\succeq0$, then
  by~\eqref{eq:J-recursion}
  \[
    J^{(k+1)}_{\theta_2}-J^{(k+1)}_{\theta_1}
    =\bigl(\mathbf 1_{2\times2}\otimes(J^{(k)}_{\theta_2}-J^{(k)}_{\theta_1})\bigr)\circ T_{\theta_2}
     +\bigl(\mathbf 1_{2\times2}\otimes J^{(k)}_{\theta_1}\bigr)\circ(T_{\theta_2}-T_{\theta_1}).
  \]
  Kronecker products and (by the Schur product theorem) entrywise products of positive semidefinite
  matrices are positive semidefinite, so both terms are, and so is
  $J^{(k+1)}_{\theta_1}=(\mathbf 1_{2\times2}\otimes J^{(k)}_{\theta_1})\circ T_{\theta_1}$.

  For the consequence take $\theta_1=0$, $\theta_2=\theta$. Given $\varphi:[0,1]\to\R$ let
  $v_a=\varphi(x_k(a))$. Then
  \[
    \iint\varphi(x)\varphi(y)\,d\bigl(J_{\theta,k}-\mu_k\otimes\mu_k\bigr)
    =v^\top\bigl(J^{(k)}_\theta-J^{(k)}_0\bigr)v\ \ge\ 0. \qedhere
  \]
\end{proof}

\subsection{The basic coupling inequality}

\begin{lemma}\label{lem:coupling}
  Let $\cF$ be union-closed and nonempty, and $\theta\in[0,1]$. Then
  \begin{equation}\label{eq:coupling}
    H(A)\ \ge\ \sum_{k=1}^n\iint h\bigl(r_\theta(x,y)\bigr)\,dJ_{\theta,k}(x,y).
  \end{equation}
  For $\theta=0$, writing $H_k=H(A_k\mid A_{<k})$, this reads
  \begin{equation}\label{eq:coupling0}
    H(A)\ \ge\ \sum_{k=1}^n\Bigl[2(1-p_k)H_k+\iint K_2\,d(\mu_k\otimes\mu_k)\Bigr].
  \end{equation}
\end{lemma}

\begin{proof}
  Let $(A,B)\sim\mix(\theta)$. Since $A,B\in\cF$ and $\cF$ is union-closed, $A\vee B$ takes values in
  $\cF$, so $H(A\vee B)\le\log_2|\cF|=H(A)$. By the chain rule, and because $(A\vee B)_{<k}$ is a function
  of $(A_{<k},B_{<k})$,
  \[
    H(A\vee B)=\sum_{k}H\bigl(A_k\vee B_k\mid(A\vee B)_{<k}\bigr)\ \ge\ \sum_kH\bigl(A_k\vee B_k\mid A_{<k},B_{<k}\bigr).
  \]
  By \cref{lem:mix-basic}(b) the $k$-th term equals
  $\sum_{a,b}J^{(k)}_\theta(a,b)\,h\bigl(r_\theta(x_k(a),x_k(b))\bigr)=\iint h(r_\theta)\,dJ_{\theta,k}$.
  This proves~\eqref{eq:coupling}.

  For $\theta=0$ we have $r_0=u_0$, $J_{0,k}=\mu_k\otimes\mu_k$, and by definition of $K_2$,
  $h(u_0(x,y))=(1-y)h(x)+(1-x)h(y)+K_2(x,y)$. Integrating against $\mu_k\otimes\mu_k$ and
  using~\eqref{eq:moments} ($\int x\,d\mu_k=p_k$, $\int h\,d\mu_k=H_k$) gives~\eqref{eq:coupling0}.
\end{proof}

\section{A weighted conditional-entropy inequality}\label{sec:weighted}

In this section we prove an inequality for an arbitrary union-closed family and an arbitrary order of
its coordinates, weighting the conditional entropy of each coordinate by its frequency
(\cref{thm:weighted}). Its constant $\cw$ lies just below the single-letter limit $\cstar$, so on its
own it gives nothing new; its role is that it holds for \emph{every} union-closed family, and in
\cref{sec:active} it is applied to all conditional fibres of $\cF$ at once.

Let
\[
  \thw=\frac{5302282237}{50000000000},\qquad
  \cw=\frac{382885259}{1000000000},\qquad
  \lamw=\frac1{2(1-\cw)}=\frac{500000000}{617114741},
\]
and define the symmetric function
\[
  F_{\mathrm w}(x,y)=\lamw\,K_2(x,y)+(1-\lamw)\,h\bigl(r_{\thw}(x,y)\bigr),\qquad(x,y)\in[0,1]^2 .
\]

\begin{complemma}\label{clem:F}
  $F_{\mathrm w}(x,y)\ge0$ for all $(x,y)\in[0,1]^2$.
\end{complemma}

By symmetry it suffices to consider $x\le y$. If $x=0$ or $y=1$ then $K_2(x,y)=0$ (see the proof of
\cref{lem:K2-series}) and $F_{\mathrm w}(x,y)=(1-\lamw)h(r_{\thw}(x,y))\ge0$. The part of
$\{0<x\le y<1\}$ outside the square $[10^{-4},1-10^{-4}]^2$, where $h$ is singular, is handled by
elementary estimates in Appendix~\ref{app:elementary} (\cref{prop:F-boundary}). On the square itself
$F_{\mathrm w}$ is smooth and the inequality is verified by interval arithmetic
(\cref{sec:verification}); the minimum of $F_{\mathrm w}$ there is positive but very small, because
$\cw$ was chosen as close to the diagonal optimum as the computation allows (\cref{rem:diagonal}).

\begin{theorem}[weighted inequality]\label{thm:weighted}
  Let $\cG\subseteq\{0,1\}^m$ be a nonempty union-closed family, $Y\sim\Unif(\cG)$, and let
  $s_1,\dots,s_m$ be any ordering of $[m]$. Then
  \[
    \sum_{j=1}^m\Pr[Y_{s_j}=1]\;H\bigl(Y_{s_j}\mid Y_{s_1},\dots,Y_{s_{j-1}}\bigr)\ \ge\ \cw\,H(Y).
  \]
\end{theorem}

\begin{proof}
  Relabel so that $s_j=j$, and write $p_j=\Pr[Y_j=1]$, $H_j=H(Y_j\mid Y_{<j})$, and $\mu_j$,
  $J_{\theta,j}$ for the measures of \cref{sec:couplings} built from $\cG$. Apply
  \cref{lem:coupling} to $\cG$ with $\theta=0$, in the form~\eqref{eq:coupling0}, and with
  $\theta=\thw$, in the form~\eqref{eq:coupling}, and take the convex combination with weights $\lamw$
  and $1-\lamw$ (both lie in $(0,1)$):
  \[
    H(Y)\ \ge\ 2\lamw\sum_j(1-p_j)H_j+\sum_j\Bigl[\lamw\iint K_2\,d(\mu_j\otimes\mu_j)
      +(1-\lamw)\iint h(r_{\thw})\,dJ_{\thw,j}\Bigr].
  \]
  By \cref{lem:loewner}, $J_{\thw,j}\succeq\mu_j\otimes\mu_j$, so \cref{lem:K2-series} gives
  $\iint K_2\,d(\mu_j\otimes\mu_j)\ge\iint K_2\,dJ_{\thw,j}$. Hence the $j$-th bracket is at least
  \[
    \iint\bigl[\lamw K_2+(1-\lamw)h(r_{\thw})\bigr]\,dJ_{\thw,j}=\iint F_{\mathrm w}\,dJ_{\thw,j}\ \ge\ 0
  \]
  by \cref{clem:F}, since $J_{\thw,j}$ is a probability measure. Therefore, using
  $2\lamw=1/(1-\cw)$ and the chain rule $\sum_jH_j=H(Y)$,
  \[
    H(Y)\ \ge\ \frac1{1-\cw}\sum_j(1-p_j)H_j=\frac1{1-\cw}\Bigl(H(Y)-\sum_jp_jH_j\Bigr),
  \]
  which rearranges to $\sum_jp_jH_j\ge\cw H(Y)$.
\end{proof}

Since $\sum_jH_j=H(Y)>0$ when $|\cG|\ge2$, \cref{thm:weighted} alone shows that some coordinate has
frequency at least $\cw$.

\begin{remark}\label{rem:diagonal}
  The weight $\lamw=1/(2(1-\cw))$ is forced by the last step of the proof; it is exactly the lower
  bound on the weight of the independent coupling that Moffat's component-hiding argument imposes on
  any single-letter certificate of the constant $\cw$ that uses the independent protocol and whose
  other classes admit component hiding~\cite{Moffat2026}. On the
  diagonal, $r_\theta(x,x)=\theta x+(1-\theta)(2x-x^2)$, and the condition
  $\inf_{0<x<1}F_{\mathrm w}(x,x)\ge0$ is equivalent to
  \[
    \cw\ \le\ \frac12\Bigl(1-\sup_{0<x<1}\frac{-K_2(x,x)}{h(r_{\thw}(x,x))}\Bigr).
  \]
  Numerically the supremum is attained at $x\approx0.30909$, and the right-hand side equals
  \[
    0.38288525996679779\ldots,
  \]
  which agrees in all digits given in~\cite{CostaSadhu2026,Quantavane2026}
  with the limit $\cstar$ of Costa and Sadhu. The constant $\cw$ lies about $10^{-9}$ below it, which
  leaves a margin for the interval computation. Thus \cref{thm:weighted} sits at the single-letter
  limit and not beyond it.
\end{remark}

\begin{remark}[relation to Costa--Sadhu]\label{rem:cs}
  The proof of \cref{thm:weighted} is a sum of per-coordinate inequalities. For every finitely
  supported probability measure $\mu$ on $[0,1]$ with mean $p$ and every finitely supported
  self-coupling $J$ of $\mu$ with $J\succeq\mu\otimes\mu$,
  \begin{equation}\label{eq:weighted-local}
    \lamw\iint h(u_0)\,d(\mu\otimes\mu)+(1-\lamw)\iint h(r_{\thw})\,dJ\ \ge\ \frac{1-p}{1-\cw}\,H(\mu).
  \end{equation}
  Indeed, the left-hand side equals $2\lamw(1-p)H(\mu)+\lamw\iint K_2\,d(\mu\otimes\mu)+(1-\lamw)\iint
  h(r_{\thw})\,dJ$ (\cref{sec:prelim}), and the last two terms together are at least
  $\iint F_{\mathrm w}\,dJ\ge0$, exactly as in the proof. \Cref{thm:weighted} follows by
  applying~\eqref{eq:weighted-local} at every coordinate, adding, and using Gilmer's inequality.

  Costa and Sadhu~\cite[Proposition~6.3]{CostaSadhu2026} prove an inequality of the same form for the
  independent protocol and Liu's Example~5, with weight $1/(2m_0)$ plus a small rational on the
  independent term and the constant $1-m_0=0.3828852549667978$ in place of $\cw$, for all joint laws in
  Liu's class (written in terms of the conditional probabilities of absence, $m_0$ plays the role of
  $1-\cw$). Adding their inequality along an order in the same way gives the conclusion of
  \cref{thm:weighted} with constant $1-m_0$. The local inequality that Sadhu and Ursin apply to the
  fibres~\cite[Lemma~3.1]{SadhuUrsin2026} is of this summed form, at the constant $\cstar$.

  The two proofs remove the unknown joint law in different ways. Costa and Sadhu bound the entropy
  term of Example~5 from below by a product $\varphi(x)\varphi(y)$ and integrate the product against the
  joint law using positive correlation~\cite[Lemma~2.3]{CostaSadhu2026}; they show that estimates of
  this product type cannot go beyond $\cstar$~\cite[Section~7]{CostaSadhu2026}. Here, instead, the
  series~\eqref{eq:K2-series}, which exhibits $-K_2$ as a positive semidefinite kernel
  (\cref{lem:K2-series}), moves the $K_2$ term from $\mu\otimes\mu$ to $J$, after which a single pointwise inequality, \cref{clem:F}, suffices. Both constants lie within
  $10^{-8}$ of $\cstar$.
\end{remark}

\section{The active set and per-step quantities}\label{sec:active}

The three global ideas of this section, namely conditional fibres, coordinate orders that share a
fixed set of high-entropy coordinates, and averages over random subsets of that set, were first
used for this problem by Sadhu and Ursin~\cite{SadhuUrsin2026}; see \cref{subsec:relation}.

\Cref{thm:weighted} controls one order of the coordinates at a time, and on its own cannot go beyond
the single-letter limit. In this section we select a set $T$ of coordinates that carry most of the
entropy of $A$, order $T$ uniformly at random, and record how the conditional entropy is spread
along the random order. The result is a short list of numbers $h_k,q_k,r_k,B$ together with linear
and nonlinear inequalities between them (\cref{lem:basic-constraints,thm:nwf,thm:fibre}). In
\cref{sec:certificates,sec:linear} further inequalities between the same numbers are derived from
\cref{lem:coupling}, and \cref{sec:infeasibility} shows that the whole system is
inconsistent when every frequency is at most $\plim$.

Throughout this section $\cF\subseteq\{0,1\}^n$ is union-closed with $|\cF|\ge2$, $A\sim\Unif(\cF)$,
and
\[
  f(S)=H(A_S),\qquad f(j\mid S)=f(S\cup\{j\})-f(S)=H(A_j\mid A_S)\qquad(S\subseteq[n],\ j\in[n]).
\]
By the facts listed in \cref{sec:prelim}, $f$ is \emph{normalised} ($f(\emptyset)=0$),
\emph{monotone} ($f(S)\le f(U)$ for $S\subseteq U$) and \emph{submodular}: $f(j\mid U)\le f(j\mid S)$
for $S\subseteq U$, since conditioning does not increase entropy.

\subsection{Threshold greedy}
Fix $\delta=3/10$. Put $T_0=\emptyset$, and for $s=0,1,\dots$, as long as $T_s\ne[n]$ and
$\max_{j\notin T_s}f(j\mid T_s)>\delta$, choose a maximiser
\[
  j_{s+1}\in\operatorname*{arg\,max}_{j\notin T_s}f(j\mid T_s),\qquad T_{s+1}=T_s\cup\{j_{s+1}\}.
\]
The procedure stops after at most $n$ steps. Let $N$ be the number of steps, $T=T_N$ the
\emph{active set}, and $\bar T=[n]\setminus T$. By construction
\begin{equation}\label{eq:greedy}
  f(T_{s+1})-f(T_s)=\max_{j\notin T_s}f(j\mid T_s)>\delta\quad(0\le s<N),\qquad
  H(A_j\mid A_T)\le\delta\quad(j\in\bar T).
\end{equation}
The case $N=0$ is disposed of in \cref{lem:N0}; from now on we assume $N\ge1$.

\subsection{Per-step quantities}
Let $\pi$ be a uniformly random bijection $\{1,\dots,N\}\to T$, independent of everything else, and
$\pi(\le k)=\{\pi(1),\dots,\pi(k)\}$, with $\pi(\le0)=\emptyset$. All entropies below are computed
for a fixed $\pi$, and $\E_\pi$ then averages over $\pi$. For $0\le k<N$ let
\[
  X_{\pi,k}=\Pr\bigl[A_{\pi(k+1)}=1\mid A_{\pi(\le k)}\bigr],
\]
a function of $A_{\pi(\le k)}$, and let $\mu_{\pi,k}=\mu_{\pi(k+1)\mid\pi(\le k)}$ be its law. Fix
$t_0\in(0,\cw)$; we shall use $t_0=83/250$. Define
\begin{align*}
  h_k&=\E_\pi\bigl[H(A_{\pi(k+1)}\mid A_{\pi(\le k)})\bigr]=\E_\pi\Bigl[\int h\,d\mu_{\pi,k}\Bigr], &
  q_k&=\E_\pi\Bigl[\int\pos{x-t_0}h(x)\,d\mu_{\pi,k}(x)\Bigr],\\
  r_k&=\pos{h_k-\Hc}, &
  B&=\tfrac1N H(A_{\bar T}\mid A_T),
\end{align*}
with $\Hc=21/25$. Thus $h_k$ is the average entropy contributed by the $(k+1)$-st coordinate of a
random order of $T$; $q_k$ is the part of it carried by conditional probabilities above $t_0$,
weighted by their excess over $t_0$; $r_k$ measures how far $h_k$ exceeds the high-entropy threshold
$\Hc$; and $B\ge0$ is the entropy left outside $T$, normalised by $N$.

\begin{lemma}\label{lem:basic-constraints}
  Suppose $p_i\le\plim$ for all $i\in[n]$. Then for $0\le k<N$,
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item $0\le h_k\le h(\plim)<\Hmax$;
    \item $h_0\ge h_1\ge\dots\ge h_{N-1}$;
    \item $\frac1N\sum_{k=0}^{N-1}h_k=\frac1N H(A_T)>\delta$;
    \item $h_k-r_k\le\Hc$, and $q_k,r_k,B\ge0$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (i) Conditioning does not increase entropy, so for every $\pi$
  \[
    0\le H(A_{\pi(k+1)}\mid A_{\pi(\le k)})\le H(A_{\pi(k+1)})=h(p_{\pi(k+1)})\le h(\plim),
  \]
  since $p_{\pi(k+1)}\le\plim<1/2$ and $h$ is increasing on $[0,1/2]$. Averaging over $\pi$ gives
  $0\le h_k\le h(\plim)$. Finally $h(\plim)=0.96025702\ldots<\Hmax=480129/500000$, a single
  evaluation of $h$ at a rational point.

  (ii) Let $\pi'$ be $\pi$ with the values at positions $k+1$ and $k+2$ exchanged; it is again
  uniformly distributed. Since $\pi'(\le k)=\pi(\le k)$ and $\pi'(k+1)=\pi(k+2)$,
  \[
    h_{k+1}=\E_\pi H\bigl(A_{\pi(k+2)}\mid A_{\pi(\le k+1)}\bigr)
      \le\E_\pi H\bigl(A_{\pi(k+2)}\mid A_{\pi(\le k)}\bigr)
      =\E_{\pi'} H\bigl(A_{\pi'(k+1)}\mid A_{\pi'(\le k)}\bigr)=h_k ,
  \]
  where the inequality is again because conditioning does not increase entropy.

  (iii) For every fixed $\pi$ the chain rule gives
  $\sum_{k<N}H(A_{\pi(k+1)}\mid A_{\pi(\le k)})=H(A_T)$, so $\sum_kh_k=H(A_T)=f(T)$. Applying the
  chain rule instead along the greedy order and using~\eqref{eq:greedy},
  $f(T)=\sum_{s<N}\bigl(f(T_{s+1})-f(T_s)\bigr)>N\delta$.

  (iv) If $h_k\ge\Hc$ then $h_k-r_k=\Hc$; otherwise $r_k=0$ and $h_k<\Hc$. Nonnegativity of
  $q_k$, $r_k$ and $B$ is clear from the definitions.
\end{proof}

\subsection{The random-subset inequality}

The first inequality uses only that $f$ is monotone and submodular, that $T$ was built greedily, and
that $\pi$ is uniform.
It says that a coordinate chosen at a late step of the greedy procedure still adds more than
$\delta$, while the early greedy steps add at least as much as a random choice would; comparing the
two with the profile $h_0\ge h_1\ge\cdots$ bounds the average of the $h_k$ from below in terms of
its first $m$ terms.

\begin{theorem}[random-subset inequality]\label{thm:nwf}
  For all integers $1\le m\le N$ and $0\le k\le N$,
  \[
    \frac1N\sum_{j<N}h_j\ \ge\ \Bigl(1-\bigl(1-\tfrac kN\bigr)^{N/m}\Bigr)\frac1N\sum_{j<m}h_j
      +\Bigl(1-\frac kN\Bigr)\delta .
  \]
\end{theorem}

\begin{proof}
  Fix $m$ and $k$. Let $R$ be a uniformly random $m$-element subset of $T$, and put
  $F=\E f(R)$. The set $\pi(\le m)$ is a uniformly random $m$-subset of $T$, and by the chain rule
  $f(\pi(\le m))=\sum_{j<m}H(A_{\pi(j+1)}\mid A_{\pi(\le j)})$; hence
  \begin{equation}\label{eq:Fm}
    F=\sum_{j<m}h_j\ \ge\ 0 .
  \end{equation}

  \emph{Step 1: one greedy step.} Let $0\le s<k$ and let $R\subseteq T$ be any $m$-subset. Write
  $R\setminus T_s=\{x_1,\dots,x_t\}$. By monotonicity, the chain rule and submodularity,
  \[
    f(R)-f(T_s)\le f(R\cup T_s)-f(T_s)=\sum_{\ell=1}^tf\bigl(x_\ell\mid T_s\cup\{x_1,\dots,x_{\ell-1}\}\bigr)
      \le\sum_{\ell=1}^tf(x_\ell\mid T_s).
  \]
  Each $x_\ell$ lies outside $T_s$, so by the choice of $j_{s+1}$ we have
  $f(x_\ell\mid T_s)\le f(T_{s+1})-f(T_s)$. Therefore
  \[
    f(R)-f(T_s)\le|R\setminus T_s|\,\bigl(f(T_{s+1})-f(T_s)\bigr).
  \]
  Now take expectations over $R$. Each of the $N-s$ elements of $T\setminus T_s$ lies in $R$ with
  probability $m/N$, so $\E|R\setminus T_s|=m(N-s)/N$, and
  $F-f(T_s)\le\frac{m(N-s)}N\bigl(f(T_{s+1})-f(T_s)\bigr)$. Rearranged,
  \begin{equation}\label{eq:nwf-step}
    F-f(T_{s+1})\ \le\ \Bigl(1-\frac N{m(N-s)}\Bigr)\bigl(F-f(T_s)\bigr)\qquad(0\le s<k).
  \end{equation}

  \emph{Step 2: the first $k$ steps.} We claim
  \begin{equation}\label{eq:nwf-k}
    f(T_k)\ \ge\ \Bigl(1-\bigl(1-\tfrac kN\bigr)^{N/m}\Bigr)F .
  \end{equation}
  If $f(T_k)\ge F$ this holds because $F\ge0$ and the bracket lies in $[0,1]$; for $k=0$ the
  bracket vanishes and~\eqref{eq:nwf-k} reads $f(\emptyset)\ge0$.
  Otherwise $f(T_k)<F$, and by monotonicity $F-f(T_s)>0$ for all $s\le k$. Then the factor
  $1-N/(m(N-s))$ in~\eqref{eq:nwf-step} must be positive for every $s<k$, since the left-hand side
  is positive. By Bernoulli's inequality $(1+u)^\rho\ge1+\rho u$, valid for $\rho\ge1$ and $u\ge-1$,
  applied with $\rho=N/m$ and $u=-1/(N-s)$,
  \[
    0\ <\ 1-\frac N{m(N-s)}\ \le\ \Bigl(\frac{N-s-1}{N-s}\Bigr)^{N/m}\qquad(0\le s<k).
  \]
  Multiplying the inequalities~\eqref{eq:nwf-step} for $s=0,\dots,k-1$, all of whose factors are
  positive, and using $f(T_0)=0$, the product telescopes:
  \[
    F-f(T_k)\ \le\ \prod_{s=0}^{k-1}\Bigl(\frac{N-s-1}{N-s}\Bigr)^{N/m}F=\Bigl(\frac{N-k}N\Bigr)^{N/m}F ,
  \]
  which is~\eqref{eq:nwf-k}.

  \emph{Step 3: the remaining steps.} By~\eqref{eq:greedy},
  $f(T)-f(T_k)=\sum_{s=k}^{N-1}\bigl(f(T_{s+1})-f(T_s)\bigr)\ge(N-k)\delta$. Adding this
  to~\eqref{eq:nwf-k}, substituting~\eqref{eq:Fm} and $f(T)=\sum_{j<N}h_j$
  (\cref{lem:basic-constraints}(iii)), and dividing by $N$ gives the theorem.
\end{proof}

\subsection{The fibre inequality}

The second inequality is where \cref{thm:weighted} enters. Conditioning $\cF$ on the values of the
first $k$ coordinates of the random order produces a union-closed fibre, and \cref{thm:weighted}
applies to the fibre with the remaining coordinates of $T$ first and those of $\bar T$ last. The
coordinates of $\bar T$ have small conditional entropy and are charged to $B$; for those of $T$ we
keep only the part of the weighted sum carried by conditional frequencies above $t_0$, and the
exchangeability of the random order turns the resulting inequality into a statement about $q_k$.

\begin{theorem}[fibre inequality]\label{thm:fibre}
  For $0\le k<N$,
  \[
    q_k\ \ge\ \frac{\cw-t_0}{N-k}\sum_{j=k}^{N-1}h_j\;-\;(1-\cw)\frac{N}{N-k}\,B .
  \]
\end{theorem}

\begin{proof}
  Fix $k$ and a bijection $\pi$, put $S=\pi(\le k)$, and fix an ordering of $\bar T$. For
  $a\in\supp(A_S)$ and $u\notin S$ let $p_u(a)=\Pr[A_u=1\mid A_S=a]$, and for $k<\rho\le N$ let
  \[
    H_\rho(a)=H\bigl(A_{\pi(\rho)}\mid A_S=a,\ A_{\pi(k+1)},\dots,A_{\pi(\rho-1)}\bigr),
  \]
  the conditional entropy computed in the conditional probability space $\{A_S=a\}$.

  \emph{Step 1: one fibre.} By \cref{lem:fibre-closed} the conditional law of $A_{[n]\setminus S}$ given
  $A_S=a$ is uniform on the nonempty union-closed family $\cF_a$. Apply \cref{thm:weighted} to
  $\cF_a$ with the order $\pi(k+1),\dots,\pi(N)$ followed by the chosen order of $\bar T$. The
  frequencies in $\cF_a$ are the $p_u(a)$, so
  \[
    \sum_{\rho=k+1}^Np_{\pi(\rho)}(a)\,H_\rho(a)+\Sigma_{\bar T}(a)\ \ge\ \cw\,H\bigl(A_{[n]\setminus S}\mid A_S=a\bigr),
  \]
  where $\Sigma_{\bar T}(a)$ is the sum of the terms indexed by $\bar T$. Since every frequency is at
  most $1$, the chain rule gives $\Sigma_{\bar T}(a)\le H_{\bar T}(a):=H(A_{\bar T}\mid A_S=a,A_{T\setminus S})$,
  and by the chain rule again $H(A_{[n]\setminus S}\mid A_S=a)=\sum_{\rho=k+1}^NH_\rho(a)+H_{\bar T}(a)$.
  Substituting both and subtracting $t_0\sum_\rho H_\rho(a)+H_{\bar T}(a)$ from both sides,
  \begin{equation}\label{eq:fibre-a}
    \sum_{\rho=k+1}^N\bigl(p_{\pi(\rho)}(a)-t_0\bigr)H_\rho(a)\ \ge\
      (\cw-t_0)\sum_{\rho=k+1}^NH_\rho(a)-(1-\cw)\,H_{\bar T}(a).
  \end{equation}

  \emph{Step 2: truncation.} Since $H_\rho(a)\ge0$, and since conditioning does not increase entropy,
  \[
    \bigl(p_{\pi(\rho)}(a)-t_0\bigr)H_\rho(a)\ \le\ \pos{p_{\pi(\rho)}(a)-t_0}H_\rho(a)
      \ \le\ \pos{p_{\pi(\rho)}(a)-t_0}\,h\bigl(p_{\pi(\rho)}(a)\bigr),
  \]
  because $H_\rho(a)\le H(A_{\pi(\rho)}\mid A_S=a)=h(p_{\pi(\rho)}(a))$. Hence the left-hand side
  of~\eqref{eq:fibre-a} may be replaced by $\sum_\rho\pos{p_{\pi(\rho)}(a)-t_0}h(p_{\pi(\rho)}(a))$.

  \emph{Step 3: average over $a$.} Now let $a$ be distributed as $A_S$. Then $p_u(A_S)=X_{u\mid S}$,
  $\E H_\rho(A_S)=H(A_{\pi(\rho)}\mid A_{\pi(\le\rho-1)})$, and, since $S\cup(T\setminus S)=T$,
  $\E H_{\bar T}(A_S)=H(A_{\bar T}\mid A_T)=NB$. So for every fixed $\pi$,
  \[
    \sum_{\rho=k+1}^N\E\Bigl[\pos{X_{\pi(\rho)\mid S}-t_0}h\bigl(X_{\pi(\rho)\mid S}\bigr)\Bigr]\ \ge\
      (\cw-t_0)\sum_{\rho=k+1}^NH\bigl(A_{\pi(\rho)}\mid A_{\pi(\le\rho-1)}\bigr)-(1-\cw)NB .
  \]

  \emph{Step 4: average over $\pi$.} For $k<\rho\le N$, exchanging the values of $\pi$ at
  positions $k+1$ and $\rho$ preserves the uniform law of $\pi$ and the set $\pi(\le k)$, so the
  pair $(\pi(\le k),\pi(\rho))$ has the same law as $(\pi(\le k),\pi(k+1))$. Hence each of the
  $N-k$ terms on the left has expectation over $\pi$ equal to $q_k$ (recall
  $X_{\pi(k+1)\mid\pi(\le k)}=X_{\pi,k}$ has law $\mu_{\pi,k}$). On the right, the term with index
  $\rho$ has expectation $h_{\rho-1}$, and $B$ does not depend on $\pi$. Therefore
  \[
    (N-k)\,q_k\ \ge\ (\cw-t_0)\sum_{j=k}^{N-1}h_j-(1-\cw)NB ,
  \]
  and dividing by $N-k$ proves the theorem.
\end{proof}

\begin{remark}\label{rem:fibre}
  Two features of the proof are essential. First, \cref{thm:weighted} is used for the fibres
  $\cF_a$, which are arbitrary union-closed families about which nothing is known beyond
  \cref{lem:fibre-closed}; this is why it was proved for every union-closed family and every order.
  Second, the truncation at $t_0$ is what makes the left-hand side depend only on the law
  $\mu_{\pi,k}$ of a single conditional probability: the factor $\pos{x-t_0}$ is nonnegative, so the
  conditional entropy $H_\rho(a)$, which depends on the order of the suffix, can be replaced by
  the larger quantity $h(p_{\pi(\rho)}(a))$. In \cref{sec:linear} the average of the $q_k$ is
  bounded from above, using \cref{lem:coupling} and the certificates of \cref{sec:certificates};
  \cref{thm:fibre} bounds the same quantities from below, and the two together with
  \cref{thm:nwf} are what rule out every admissible profile $(h_k)$.
\end{remark}

\section{One-step surplus bounds from certificates}\label{sec:certificates}

\Cref{sec:active} produced inequalities between the numbers $h_k,q_k,r_k,B$ that come from
\cref{thm:weighted} and from the greedy construction. The remaining inequalities come from
Gilmer's comparison of $A$ with the union of two random members of $\cF$ itself, applied step by step along an order of the
coordinates. In this section we isolate the contribution of one step, the \emph{one-step surplus}
$\cE(\mu,J)$, and bound it from below in terms of simple functionals of the conditional law $\mu$
(\cref{lem:lift}). The bounds are obtained from four finite-dimensional certificates, whose
validity is a computation (\cref{clem:certs}).

\subsection{The one-step surplus}

Fix
\[
  \lambda=\frac{209}{250},\qquad\theta=\frac4{25},\qquad t_0=\frac{83}{250},\qquad
  \delta=\frac3{10},\qquad\Hc=\frac{21}{25}.
\]
By a \emph{self-coupling} of a probability measure $\mu$ on $[0,1]$ we mean a probability measure on
$[0,1]^2$ both of whose marginals are $\mu$. For a finitely supported probability measure $\mu$ on
$[0,1]$ and a finitely supported self-coupling $J$ of $\mu$ put
\[
  \cE(\mu,J)=\lambda\iint h(u_0)\,d(\mu\otimes\mu)+(1-\lambda)\iint h(r_\theta)\,dJ-H(\mu),
\]
where, here and below,
\[
  H(\mu)=\int h\,d\mu,\qquad \psi(x)=\pos{x-t_0}h(x),\qquad \Psi(\mu)=\int\psi\,d\mu .
\]
Thus $q_k=\E_\pi\Psi(\mu_{\pi,k})$ in the notation of \cref{sec:active}.

\begin{lemma}[surplus along an order]\label{lem:surplus-sum}
  Let $\cF$ be union-closed and nonempty, and let $\mu_k$ and $J_{\theta,k}$ be the measures of
  \cref{sec:couplings} for some order of the coordinates. Then $J_{\theta,k}$ is a self-coupling of
  $\mu_k$ with $J_{\theta,k}\succeq\mu_k\otimes\mu_k$, and
  \[
    \sum_{k=1}^n\cE(\mu_k,J_{\theta,k})\ \le\ 0 .
  \]
\end{lemma}

\begin{proof}
  The first two assertions were noted before \cref{lem:loewner} and in that lemma. Take the
  convex combination, with weights $\lambda$ and $1-\lambda$, of~\eqref{eq:coupling} for $\theta=0$
  (where $r_0=u_0$ and $J_{0,k}=\mu_k\otimes\mu_k$) and for $\theta=4/25$:
  \[
    H(A)\ \ge\ \sum_k\Bigl[\lambda\iint h(u_0)\,d(\mu_k\otimes\mu_k)+(1-\lambda)\iint h(r_\theta)\,dJ_{\theta,k}\Bigr].
  \]
  By the chain rule $H(A)=\sum_kH(A_k\mid A_{<k})=\sum_kH(\mu_k)$; subtracting gives the claim.
\end{proof}

So the surpluses along any order sum to at most zero. If every step had nonnegative surplus with a
little to spare, this would be a contradiction; the difficulty is that a single step may have
slightly negative surplus. \Cref{lem:lift} below shows that the loss of one step is at most
$\Lf H(\mu)$ with a tiny constant $\Lf$, and that the bound gains a positive term when the
step has low entropy, high entropy, or mass of $\mu$ above $t_0$. In \cref{sec:linear} these bounds
are summed along the orders of \cref{sec:active}.

The difficulty in bounding $\cE(\mu,J)$ from below is that nothing is known about $J$ beyond its
marginals and the Loewner inequality $J\succeq\mu\otimes\mu$. A certificate removes $J$ in two moves:
it bounds $h(r_\theta)$ pointwise from below by a positive semidefinite kernel plus a separable
function, whose integral against $J$ is at least its integral against $\mu\otimes\mu$; what remains is
an integral against $\mu\otimes\mu$ only, and is bounded below by a second pointwise inequality, using
the constraint $\int x\,d\mu\le\plim$ through nonnegative multipliers.

\subsection{Basis functions}

Let $0=g_0<g_1<\dots<g_{44}=1$ be the $45$ rational grid points listed in
Appendix~\ref{app:constants}. Note $g_1=1/500$, $g_{19}=t_0$, $g_{32}=23/50$, $g_{33}=1/2$ and
$g_{34}=27/50$. For $x\in[g_i,g_{i+1}]$ define
\[
  t(x)=\begin{cases}
    \dfrac{h(x)-h(g_i)}{h(g_{i+1})-h(g_i)}, & i\notin\{32,33\},\\[2ex]
    \dfrac{x-g_i}{g_{i+1}-g_i}, & i\in\{32,33\},
  \end{cases}
\]
and let $\elin(x)\in\R^{45}$ be the vector with entries $1-t(x)$ in position $i$, $t(x)$ in position
$i+1$, and $0$ elsewhere (positions are numbered $0,\dots,44$). Every interval
$[g_i,g_{i+1}]$ lies in $[0,1/2]$ or in $[1/2,1]$, where $h$ is strictly monotone, so
$t(x)\in[0,1]$ in both cases of the definition; at a grid point both adjacent definitions give the same vector, so
$\elin:[0,1]\to\R^{45}$ is well defined and continuous, with nonnegative entries summing to $1$.
Interpolating in $h$ rather than in $x$ lets the basis follow the infinite slope of $h$ at $0$ and
$1$; on the two intervals adjacent to $1/2$ we interpolate linearly in $x$ instead.

The second map $\epsd:[0,1]\to\R^{45}$ agrees with $\elin$ on $[g_1,1]$, while for $x\in[0,g_1]$ it has
entries $1-s(x)$ and $s(x)$ in positions $0$ and $1$, where
\[
  s(x)=\sqrt{h(x)/h(g_1)}\in[0,1].
\]
The square root ensures that a quadratic form $\epsd(x)^\top P\,\epsd(x)$ can be of order $h(x)$
near $x=0$, which is the order of the other terms in the certificates, rather than of order
$h(x)^2$.

For a vector $a\in\R^{45}$ and a symmetric matrix $M\in\R^{45\times45}$ we write
\[
  a(x)=a^\top\elin(x),\qquad M(x,y)=\epsd(x)^\top M\,\epsd(y).
\]
If $a\ge0$ entrywise then $a(x)\ge0$ for all $x$, and $M(x,y)$ is symmetric in $(x,y)$.

\subsection{The certificates}

A certificate $r\in\{\crtL,\crtcs,\crtgt,\crtchi\}$ consists of symmetric rational matrices
$P_r,S_r\in\Q^{45\times45}$ and rational vectors $\phi_r,w_r,v_r\in\Q^{45}$, with $v_r=0$ for
$r\in\{\crtL,\crtcs\}$; the data are given in the accompanying files (Appendix~\ref{app:data}). Put
\begin{align*}
  G_{1,r}(x,y)&=h\bigl(r_\theta(x,y)\bigr)-P_r(x,y)-\phi_r(x)-\phi_r(y),\\
  Q_r(x,y)&=\lambda\,h\bigl(u_0(x,y)\bigr)+(1-\lambda)\bigl(P_r(x,y)+\phi_r(x)+\phi_r(y)\bigr)-\tfrac12\bigl(h(x)+h(y)\bigr)\\
  &\quad-S_r(x,y)-(\plim-x)\,w_r(y)-(\plim-y)\,w_r(x),
\end{align*}
and, with $\tilde h(x,y)=\frac12(h(x)+h(y))$ and $\tilde\psi(x,y)=\frac12(\psi(x)+\psi(y))$,
\begin{align*}
  G_{2,\crtL}&=Q_{\crtL}+\Lf\,\tilde h,\\
  G_{2,\crtcs}&=Q_{\crtcs}+\Lf\,\tilde h-c_s\,\tilde\psi,\\
  G_{2,\crtgt}(x,y)&=Q_{\crtgt}(x,y)-g_t\,\tilde h(x,y)\\
  &\quad-\bigl(\delta-h(x)\bigr)v_{\crtgt}(y)-\bigl(\delta-h(y)\bigr)v_{\crtgt}(x),\\
  G_{2,\crtchi}(x,y)&=Q_{\crtchi}(x,y)+\Lf\,\tilde h(x,y)-\chi\bigl(\tilde h(x,y)-\Hc\bigr)\\
  &\quad-\bigl(h(x)-\Hc\bigr)v_{\crtchi}(y)-\bigl(h(y)-\Hc\bigr)v_{\crtchi}(x),
\end{align*}
where
\[
  \Lf=\frac{33083}{50000000},\qquad c_s=\frac{94691}{2000000},\qquad
  g_t=\frac{152303}{10000000},\qquad \chi=\frac{36061}{2000000}.
\]
All these functions are continuous and symmetric on $[0,1]^2$.

\begin{complemma}\label{clem:certs}
  For each $r\in\{\crtL,\crtcs,\crtgt,\crtchi\}$: the matrices $P_r$ and $S_r$ are positive
  semidefinite, the vectors $w_r$ and $v_r$ are entrywise nonnegative, and
  \[
    G_{1,r}(x,y)\ge0,\qquad G_{2,r}(x,y)\ge0\qquad\text{for all }(x,y)\in[0,1]^2 .
  \]
\end{complemma}

The sign conditions are finite checks in exact arithmetic, and positive semidefiniteness is
certified by a Cholesky factorisation in interval arithmetic. The eight two-variable
inequalities are verified by interval arithmetic on a subdivision of $[0,1]^2$ into boxes, with
separate estimates near the edges where $h$ is singular; see \cref{sec:verification}.

The four certificates play different roles. $\crtL$ shows that a single step loses at most
$\Lf H(\mu)$; since $\Lf\approx6.6\cdot10^{-4}$, this loss is very small. $\crtcs$ adds a gain
proportional to the mass of $\mu$ above $t_0$, measured by $\Psi(\mu)$. $\crtgt$ shows that a step
of low entropy, $H(\mu)\le\delta$, has a definite gain $g_tH(\mu)$; the multiplier $v_{\crtgt}$ is
how the condition $H(\mu)\le\delta$ enters. $\crtchi$ similarly rewards a step of high entropy,
$H(\mu)\ge\Hc$, in proportion to the excess $H(\mu)-\Hc$.

\subsection{The lifting lemma}

\begin{lemma}\label{lem:lift}
  Assume \cref{clem:certs}. Let $\mu$ be a finitely supported probability measure on $[0,1]$ with
  $\int x\,d\mu\le\plim$, and let $J$ be a finitely supported self-coupling of $\mu$ with
  $J\succeq\mu\otimes\mu$. Then
  \begin{enumerate}[label=\textup{(B\arabic*)}]
    \item $\cE(\mu,J)\ge-\Lf H(\mu)$;
    \item $\cE(\mu,J)\ge-\Lf H(\mu)+c_s\Psi(\mu)$;
    \item if $H(\mu)\le\delta$, then $\cE(\mu,J)\ge g_tH(\mu)$;
    \item $\cE(\mu,J)\ge-\Lf H(\mu)+\chi\,\pos{H(\mu)-\Hc}$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  \emph{Step 1: the core bound.} We show that for every $r$,
  \begin{equation}\label{eq:core}
    \cE(\mu,J)\ \ge\ \iint Q_r\,d(\mu\otimes\mu).
  \end{equation}
  Since $J$ is a nonnegative measure and $G_{1,r}\ge0$,
  \[
    \iint h(r_\theta)\,dJ\ \ge\ \iint\bigl(P_r(x,y)+\phi_r(x)+\phi_r(y)\bigr)\,dJ(x,y).
  \]
  Write $P_r=\sum_\ell\kappa_\ell\,b_\ell b_\ell^\top$ with $\kappa_\ell\ge0$ (spectral decomposition), and
  $\varphi_\ell(x)=b_\ell^\top\epsd(x)$, so that $P_r(x,y)=\sum_\ell\kappa_\ell\varphi_\ell(x)\varphi_\ell(y)$. By
  \cref{def:loewner}, applied to each $\varphi_\ell$,
  \[
    \iint P_r\,dJ=\sum_\ell\kappa_\ell\iint\varphi_\ell(x)\varphi_\ell(y)\,dJ
      \ \ge\ \sum_\ell\kappa_\ell\iint\varphi_\ell(x)\varphi_\ell(y)\,d(\mu\otimes\mu)=\iint P_r\,d(\mu\otimes\mu).
  \]
  Since $J$ and $\mu\otimes\mu$ both have marginals $\mu$,
  \[
    \iint\bigl(\phi_r(x)+\phi_r(y)\bigr)\,dJ=2\int\phi_r\,d\mu=\iint\bigl(\phi_r(x)+\phi_r(y)\bigr)\,d(\mu\otimes\mu);
  \]
  this is why $\phi_r$ needs no sign condition. As $1-\lambda>0$ and
  $\iint\tilde h\,d(\mu\otimes\mu)=H(\mu)$, we obtain
  \[
    \cE(\mu,J)\ \ge\ \iint\Bigl[\lambda h(u_0)+(1-\lambda)\bigl(P_r(x,y)+\phi_r(x)+\phi_r(y)\bigr)-\tilde h\Bigr]\,d(\mu\otimes\mu).
  \]
  The integrand differs from $Q_r$ by $S_r(x,y)+(\plim-x)w_r(y)+(\plim-y)w_r(x)$, whose integral is
  nonnegative: with $\bar e=\int\epsd\,d\mu\in\R^{45}$,
  \[
    \iint S_r\,d(\mu\otimes\mu)=\bar e^\top S_r\,\bar e\ \ge\ 0,
  \]
  because $S_r\succeq0$, and
  \[
    \iint\bigl[(\plim-x)w_r(y)+(\plim-y)w_r(x)\bigr]\,d(\mu\otimes\mu)
      =2\Bigl(\plim-\int x\,d\mu\Bigr)\int w_r\,d\mu\ \ge\ 0,
  \]
  because $\int x\,d\mu\le\plim$ and $w_r(y)\ge0$. This proves~\eqref{eq:core}.

  \emph{Step 2: the four bounds.} In each case we integrate the inequality $G_{2,r}\ge0$ against
  $\mu\otimes\mu$ and combine it with~\eqref{eq:core}, using
  $\iint\tilde h\,d(\mu\otimes\mu)=H(\mu)$ and $\iint\tilde\psi\,d(\mu\otimes\mu)=\Psi(\mu)$.

  (B1) With $r=\crtL$: $\iint Q_{\crtL}\,d(\mu\otimes\mu)\ge-\Lf H(\mu)$.

  (B2) With $r=\crtcs$: $\iint Q_{\crtcs}\,d(\mu\otimes\mu)\ge-\Lf H(\mu)+c_s\Psi(\mu)$.

  (B3) With $r=\crtgt$:
  \[
    \iint Q_{\crtgt}\,d(\mu\otimes\mu)\ \ge\ g_tH(\mu)+2\bigl(\delta-H(\mu)\bigr)\int v_{\crtgt}\,d\mu\ \ge\ g_tH(\mu),
  \]
  since $H(\mu)\le\delta$ and $v_{\crtgt}(y)\ge0$.

  (B4) If $H(\mu)<\Hc$ the claim is (B1). If $H(\mu)\ge\Hc$, take $r=\crtchi$:
  \begin{align*}
    \iint Q_{\crtchi}\,d(\mu\otimes\mu)&\ \ge\ -\Lf H(\mu)+\chi\bigl(H(\mu)-\Hc\bigr)
      +2\bigl(H(\mu)-\Hc\bigr)\int v_{\crtchi}\,d\mu\\
    &\ \ge\ -\Lf H(\mu)+\chi\bigl(H(\mu)-\Hc\bigr),
  \end{align*}
  since $v_{\crtchi}(y)\ge0$.
\end{proof}

\begin{remark}\label{rem:lift}
  The multipliers $w_r$ and $v_r$ are the reason the certificates can be valid at all: without them,
  $G_{2,r}\ge0$ would have to hold also at points $(x,y)$ that cannot come from a law with mean at
  most $\plim$ (resp.\ with $H(\mu)\le\delta$ or $H(\mu)\ge\Hc$), and in particular at $x=y$ close to
  $1/2$, where the surplus is negative. Multiplying the constraint $\plim-x\ge0$ (which holds on
  average) by a nonnegative function of $y$ and symmetrising is the continuous analogue of the
  reformulation--linearisation technique for quadratic programs. In the same way the matrix $S_r$ is
  a positive semidefinite slack that is integrated away.
\end{remark}

\section{The linear system \texorpdfstring{$\cP_N$}{P\_N}}\label{sec:linear}

In this section we sum the one-step bounds of \cref{lem:lift} along the random orders of
\cref{sec:active}. This gives two more linear inequalities between the numbers $h_k,q_k,r_k,B$
(\cref{lem:sumAB}) and settles the case $N=0$ (\cref{lem:N0}). Collecting everything, we obtain for
each $N\ge1$ an explicit system $\cP_N$ of linear inequalities in $3N+1$ real variables which must
be feasible if every frequency is at most $\plim$ (\cref{cor:PN}).

Throughout this section $\cF\subseteq\{0,1\}^n$ is union-closed with $|\cF|\ge2$, $A\sim\Unif(\cF)$,
we assume that
\begin{equation}\label{eq:Hlim}
  p_i\le\plim\qquad\text{for every }i\in[n],
\end{equation}
and we use the notation of \cref{sec:active} ($T$, $\bar T$, $N$, $\pi$, $\mu_{\pi,k}$, $h_k$, $q_k$, $r_k$,
$B$) and of \cref{sec:certificates} ($\lambda$, $\theta$, $\cE$, $\Psi$). We also write
\[
  \bh=\frac1N\sum_{k<N}h_k,\qquad\bar q=\frac1N\sum_{k<N}q_k,\qquad\bar r=\frac1N\sum_{k<N}r_k .
\]

\subsection{Applicability of the lifting lemma}
Fix any order $\sigma=(\sigma(1),\dots,\sigma(n))$ of $[n]$ and let $\mu_s$, $J_{\theta,s}$ be the measures of
\cref{sec:couplings} for this order. For every $s$:
\begin{itemize}
  \item $\int x\,d\mu_s=p_{\sigma(s)}\le\plim$, by~\eqref{eq:moments} and~\eqref{eq:Hlim};
  \item $J_{\theta,s}$ is a finitely supported self-coupling of $\mu_s$ with $J_{\theta,s}\succeq\mu_s\otimes\mu_s$
  (\cref{lem:surplus-sum}).
\end{itemize}
Hence \cref{lem:lift} applies to every pair $(\mu_s,J_{\theta,s})$, and \cref{lem:surplus-sum} gives
\begin{equation}\label{eq:surplus-order}
  \sum_{s=1}^n\cE(\mu_s,J_{\theta,s})\ \le\ 0 .
\end{equation}

\subsection{The case \texorpdfstring{$N=0$}{N=0}}

\begin{lemma}[$N=0$]\label{lem:N0}
  Assume~\eqref{eq:Hlim} and \cref{clem:certs}. Then the greedy procedure of \cref{sec:active} selects
  at least one coordinate, that is, $N\ge1$.
\end{lemma}

\begin{proof}
  Suppose $N=0$. Then the procedure stops at once, so $H(A_s)\le\delta$ for every $s\in[n]$. Take the
  order $1,\dots,n$. For every $s$, $H(\mu_s)=H(A_s\mid A_{<s})\le H(A_s)\le\delta$, so (B3) of
  \cref{lem:lift} gives $\cE(\mu_s,J_{\theta,s})\ge g_tH(\mu_s)$. Summing and
  using~\eqref{eq:surplus-order} and the chain rule,
  \[
    0\ \ge\ \sum_s\cE(\mu_s,J_{\theta,s})\ \ge\ g_t\sum_sH(A_s\mid A_{<s})=g_tH(A)=g_t\log_2|\cF|\ \ge\ g_t>0,
  \]
  a contradiction.
\end{proof}

\subsection{The two summed inequalities}

\begin{lemma}[summed surplus]\label{lem:sumAB}
  Assume~\eqref{eq:Hlim} and \cref{clem:certs}, and let $N\ge1$. Then
  \begin{align}
    -\Lf\,\bh+c_s\,\bar q+g_t\,B&\le0, \label{eq:sumA}\\
    -\Lf\,\bh+\chi\,\bar r+g_t\,B&\le0. \label{eq:sumB}
  \end{align}
\end{lemma}

\begin{proof}
  Fix a bijection $\pi:\{1,\dots,N\}\to T$ and an ordering $\ell_1,\dots,\ell_M$ of $\bar T$, where
  $M=n-N$. Apply the discussion above to the order
  \[
    \sigma=\bigl(\pi(1),\dots,\pi(N),\ell_1,\dots,\ell_M\bigr).
  \]
  For $s=k+1\le N$ the step measure is $\mu_s=\mu_{\pi,k}$. Split the sum
  in~\eqref{eq:surplus-order} into the \emph{head} $s\le N$ and the \emph{tail} $s>N$.

  \emph{The tail.} For $s=N+j$ we have $T\subseteq\sigma(<s)$, so by~\eqref{eq:greedy}
  \[
    H(\mu_s)=H\bigl(A_{\ell_j}\mid A_T,A_{\ell_1},\dots,A_{\ell_{j-1}}\bigr)\le H(A_{\ell_j}\mid A_T)\le\delta .
  \]
  Thus (B3) applies to every tail step, and by the chain rule
  \begin{equation}\label{eq:tail-sum}
    \sum_{s>N}\cE(\mu_s,J_{\theta,s})\ \ge\ g_t\sum_{j=1}^MH\bigl(A_{\ell_j}\mid A_T,A_{\ell_{<j}}\bigr)=g_tH(A_{\bar T}\mid A_T)=g_tNB
  \end{equation}
  (both sides vanish if $M=0$).

  \emph{Proof of~\eqref{eq:sumA}.} Apply (B2) to every head step:
  $\cE(\mu_{\pi,k},J_{\theta,k+1})\ge-\Lf H(\mu_{\pi,k})+c_s\Psi(\mu_{\pi,k})$. Adding these
  to~\eqref{eq:tail-sum} and using~\eqref{eq:surplus-order},
  \[
    0\ \ge\ -\Lf\sum_{k<N}H(\mu_{\pi,k})+c_s\sum_{k<N}\Psi(\mu_{\pi,k})+g_tNB .
  \]
  This holds for every $\pi$. Take the expectation over a uniformly random $\pi$: by definition
  $\E_\pi H(\mu_{\pi,k})=h_k$ and $\E_\pi\Psi(\mu_{\pi,k})=q_k$. Dividing by $N$ gives~\eqref{eq:sumA}.

  \emph{Proof of~\eqref{eq:sumB}.} The same argument with (B4) in place of (B2) gives, after taking
  expectations,
  \[
    0\ \ge\ -\Lf\,N\bh+\chi\sum_{k<N}\E_\pi\pos{H(\mu_{\pi,k})-\Hc}+g_tNB .
  \]
  The function $u\mapsto\pos{u-\Hc}$ is convex, so by Jensen's inequality
  $\E_\pi\pos{H(\mu_{\pi,k})-\Hc}\ge\pos{h_k-\Hc}=r_k$. Since $\chi>0$, dividing by $N$
  gives~\eqref{eq:sumB}.
\end{proof}

Every step is covered by the certificates whatever its entropy: tail steps have entropy at most
$\delta$ and use $\crtgt$; head steps use $\crtcs$ in~\eqref{eq:sumA}, and in~\eqref{eq:sumB} they
use $\crtL$ or $\crtchi$ according as their entropy is below or above $\Hc$. That $\crtL$ and
$\crtchi$ have the same loss coefficient $\Lf$ is what makes the combined bound (B4) a convex
function of $H(\mu)$, which is needed for the Jensen step.

\subsection{The system \texorpdfstring{$\cP_N$}{P\_N}}

For integers $N\ge1$ and $1\le m,k\le N$ put
\[
  c_N(m,k)=1-\Bigl(1-\frac kN\Bigr)^{N/m}\in[0,1].
\]

\begin{definition}\label{def:PN}
  For $N\ge1$, let $\cP_N$ be the set of vectors $(h,q,r,B)\in\R^N\times\R^N\times\R^N\times\R$,
  $h=(h_0,\dots,h_{N-1})$ and similarly for $q,r$, that satisfy the inequalities in
  \cref{tab:PN}, where $\bh=\frac1N\sum_kh_k$, $\bar q=\frac1N\sum_kq_k$ and $\bar r=\frac1N\sum_kr_k$.
\end{definition}

\begin{table}[ht]
  \centering\small
  \renewcommand{\arraystretch}{1.5}
  \begin{tabular}{@{}lp{0.47\textwidth}ll@{}}
    \toprule
    name & inequality & range & source\\
    \midrule
    box & $0\le h_k\le\Hmax$,\quad $q_k,r_k,B\ge0$ & $0\le k<N$ & \cref{lem:basic-constraints}(i),(iv)\\
    mono & $h_{k+1}\le h_k$ & $0\le k\le N-2$ & \cref{lem:basic-constraints}(ii)\\
    delta & $\bh\ge\delta$ & & \cref{lem:basic-constraints}(iii)\\
    chi & $h_k-r_k\le\Hc$ & $0\le k<N$ & \cref{lem:basic-constraints}(iv)\\
    nwf & $\bh\ge\dfrac{c_N(m,k)}N\displaystyle\sum_{j<m}h_j+\Bigl(1-\dfrac kN\Bigr)\delta$ & $1\le m,k\le N-1$ & \cref{thm:nwf}\\
    fibre & $q_k\ge\dfrac{\cw-t_0}{N-k}\displaystyle\sum_{j=k}^{N-1}h_j-(1-\cw)\dfrac N{N-k}B$ & $0\le k<N$ & \cref{thm:fibre}\\
    sumA & $-\Lf\,\bh+c_s\,\bar q+g_t\,B\le0$ & & \cref{lem:sumAB}\\
    sumB & $-\Lf\,\bh+\chi\,\bar r+g_t\,B\le0$ & & \cref{lem:sumAB}\\
    \bottomrule
  \end{tabular}
  \caption{The inequalities defining $\cP_N$. All constants are the exact rationals of
  Appendix~\ref{app:constants}, except the coefficients $c_N(m,k)$; $t_0=83/250$.}
  \label{tab:PN}
\end{table}

All inequalities are linear in $(h,q,r,B)$, so $\cP_N$ is a polyhedron. The \emph{nwf} family is
empty for $N=1$, and we use only $m,k\le N-1$ although \cref{thm:nwf} holds for all $1\le m\le N$ and
$0\le k\le N$;
dropping constraints only enlarges $\cP_N$. The constraint \emph{delta} is the non-strict form of
\cref{lem:basic-constraints}(iii).

\begin{corollary}\label{cor:PN}
  Assume~\eqref{eq:Hlim} and \cref{clem:F,clem:certs}. Then $N\ge1$, and the vector of actual
  quantities $(h_k,q_k,r_k,B)$ defined in \cref{sec:active}, with $t_0=83/250$, lies in $\cP_N$.
\end{corollary}

\begin{proof}
  $N\ge1$ by \cref{lem:N0}. Each row of \cref{tab:PN} is the cited result; \cref{thm:fibre} requires
  $t_0\in(0,\cw)$, which holds as $83/250=0.332<\cw$, and it rests on \cref{thm:weighted} and hence
  on \cref{clem:F}. For the box constraint, $h(\plim)<\Hmax$ was noted in
  \cref{lem:basic-constraints}(i).
\end{proof}

It remains to show that $\cP_N=\emptyset$ for every $N\ge1$. This is done in
\cref{sec:infeasibility} by exhibiting, for each $N$, nonnegative multipliers of the inequalities in
\cref{tab:PN} whose combination is a false inequality.

\section{Infeasibility of \texorpdfstring{$\cP_N$}{P\_N} for every \texorpdfstring{$N$}{N}}\label{sec:infeasibility}

We show that the polyhedron $\cP_N$ of \cref{def:PN} is empty for every $N\ge1$. By Farkas' lemma
this amounts to finding nonnegative multipliers of the inequalities of \cref{tab:PN} whose sum is a
false inequality. We use a structured family of multipliers, described in \cref{lem:weak-duality}:
the variables $q$, $r$ and $B$ are eliminated row by row, and the remaining linear form in $h$ is
bounded below by summation by parts, using that $h$ is nonincreasing and bounded by $\Hmax$. For
$N\le1299$ the multipliers are rational and are checked one $N$ at a time (\cref{clem:finiteN}); for
$N\ge1300$ they are obtained by discretising a single continuous witness, and the proof is
analytic up to a few numerical inequalities (\cref{prop:tail}).

\subsection{Weak duality}

All constants below are those of Appendix~\ref{app:constants}. Recall
$c_N(m,k)=1-(1-k/N)^{N/m}$.

\begin{definition}\label{def:cert}
  Let $N\ge1$. A \emph{dual certificate} for $N$ consists of real numbers
  $\alpha_A,\alpha_B,\nu_0\ge0$; finitely many quadruples $(\nu_\rho,m_\rho,k_\rho,\underline c_\rho)$,
  $\rho=1,\dots,R$, with $\nu_\rho\ge0$, integers $1\le m_\rho,k_\rho\le N-1$ and
  $0\le\underline c_\rho\le c_N(m_\rho,k_\rho)$ (so $R=0$ if $N=1$); and vectors
  $u_A,u_B\in\R^N$ with
  \[
    0\le u_A[k]\le\alpha_Ac_s,\qquad 0\le u_B[k]\le\alpha_B\chi\qquad(0\le k<N).
  \]
  Its \emph{derived quantities} are
  \begin{align*}
    C_B&=(\alpha_A+\alpha_B)g_t-(1-\cw)\sum_{k<N}\frac{u_A[k]}{N-k},\\
    \mathrm{Const}&=\nu_0\delta+\sum_\rho\nu_\rho\Bigl(1-\frac{k_\rho}N\Bigr)\delta-\frac{\Hc}N\sum_{k<N}u_B[k],\\
    W_j&=-(\alpha_A+\alpha_B)\Lf-\nu_0-\sum_\rho\nu_\rho+\sum_{\rho:\,j<m_\rho}\nu_\rho\underline c_\rho\\
       &\quad+(\cw-t_0)\sum_{k\le j}\frac{u_A[k]}{N-k}+u_B[j]\qquad(0\le j<N),\\
    S_s&=\frac1N\sum_{j\le s}W_j\quad(0\le s<N),\qquad M=\min\Bigl(0,\min_{s<N}S_s\Bigr).
  \end{align*}
\end{definition}

\begin{lemma}[weak duality]\label{lem:weak-duality}
  If a dual certificate for $N$ satisfies
  \begin{equation}\label{eq:cert-ok}
    C_B\ge0\qquad\text{and}\qquad\mathrm{Const}+\Hmax M>0,
  \end{equation}
  then $\cP_N=\emptyset$.
\end{lemma}

\begin{proof}
  Suppose $(h,q,r,B)\in\cP_N$ and put
  \[
    \Sigma=\alpha_A\bigl(-\Lf\,\bh+c_s\,\bar q+g_tB\bigr)+\alpha_B\bigl(-\Lf\,\bh+\chi\,\bar r+g_tB\bigr).
  \]
  By the rows \emph{sumA}, \emph{sumB} of \cref{tab:PN}, $\Sigma\le0$. We bound $\Sigma$ from below.

  \emph{Elimination of $q$.} Since $q_k\ge0$ and $0\le u_A[k]\le\alpha_Ac_s$, we have
  $\alpha_Ac_sq_k\ge u_A[k]q_k$, and by the row \emph{fibre} and $u_A[k]\ge0$,
  \begin{align*}
    \frac{\alpha_Ac_s}N\sum_kq_k&\ \ge\ \frac1N\sum_ku_A[k]\Bigl(\frac{\cw-t_0}{N-k}\sum_{j\ge k}h_j-(1-\cw)\frac N{N-k}B\Bigr)\\
    &\ =\ \frac1N\sum_jh_j\,(\cw-t_0)\sum_{k\le j}\frac{u_A[k]}{N-k}-(1-\cw)B\sum_k\frac{u_A[k]}{N-k}.
  \end{align*}

  \emph{Elimination of $r$.} Similarly $\alpha_B\chi r_k\ge u_B[k]r_k\ge u_B[k](h_k-\Hc)$ by the
  rows \emph{box} and \emph{chi}, so
  $\frac{\alpha_B\chi}N\sum_kr_k\ge\frac1N\sum_ju_B[j]h_j-\frac{\Hc}N\sum_ku_B[k]$.

  \emph{The rows delta and nwf.} By \emph{delta}, $0\ge\nu_0(\delta-\bh)$. For each $\rho$, by
  \emph{nwf}, $\underline c_\rho\le c_N(m_\rho,k_\rho)$ and $h\ge0$,
  \[
    0\ \ge\ \nu_\rho\Bigl(\bigl(1-\tfrac{k_\rho}N\bigr)\delta-\bh+\frac{\underline c_\rho}N\sum_{j<m_\rho}h_j\Bigr).
  \]

  \emph{Collecting.} Adding the last two displays to $\Sigma$ and using the two eliminations, the
  coefficients of $B$, of $1$ and of $h_j/N$ are exactly $C_B$, $\mathrm{Const}$ and $W_j$:
  \[
    0\ \ge\ \Sigma\ \ge\ C_BB+\mathrm{Const}+\frac1N\sum_{j<N}W_jh_j\ \ge\ \mathrm{Const}+\frac1N\sum_{j<N}W_jh_j,
  \]
  since $C_B\ge0$ and $B\ge0$.

  \emph{Summation by parts.} Put $h_N=0$ and $\Delta_s=h_s-h_{s+1}$ for $0\le s<N$. By the rows
  \emph{mono} and \emph{box}, $\Delta_s\ge0$ and $\sum_s\Delta_s=h_0\le\Hmax$. Since
  $h_j=\sum_{s\ge j}\Delta_s$,
  \[
    \frac1N\sum_jW_jh_j=\sum_{s<N}\Delta_sS_s\ \ge\ M\sum_s\Delta_s=Mh_0\ \ge\ \Hmax M,
  \]
  using $S_s\ge M$, $\Delta_s\ge0$ and $M\le0$. Hence $0\ge\mathrm{Const}+\Hmax M$, contradicting
  \eqref{eq:cert-ok}.
\end{proof}

\begin{remark}\label{rem:integer-power}
  If $\underline c_\rho$ is rational, the condition $\underline c_\rho\le c_N(m_\rho,k_\rho)$ is
  equivalent to $(1-\underline c_\rho)^{m_\rho}\ge(1-k_\rho/N)^N$, an inequality between rational
  numbers raised to integer powers. Hence for a certificate with rational entries every condition of
  \cref{def:cert,lem:weak-duality} can be checked in exact rational arithmetic.
\end{remark}

\subsection{Finitely many \texorpdfstring{$N$}{N}}

\begin{complemma}\label{clem:finiteN}
  For every integer $1\le N\le1299$ there is a dual certificate for $N$ with rational entries
  satisfying~\eqref{eq:cert-ok}.
\end{complemma}

Most of the certificates are obtained by discretising the continuous witness of \cref{subsec:tail}; the
others come from numerical solutions of the linear program dual to $\cP_N$, rounded to rationals
(\cref{sec:verification}). Only the outcome matters: for each $N$ the conditions of
\cref{def:cert,lem:weak-duality} are checked in exact rational arithmetic
(\cref{rem:integer-power}). Every certificate uses at most $9$ quadruples, and the smallest value of
$\mathrm{Const}+\Hmax M$ over $1\le N\le1299$ is about $2\cdot10^{-8}$. The data are part of the
accompanying files (Appendix~\ref{app:data}).

\subsection{All large \texorpdfstring{$N$}{N}}\label{subsec:tail}

For $N\ge1300$ we use one continuous witness. Its parameters are
\[
  \alpha_A=\frac{964636}{10^6},\quad\alpha_B=\frac{35364}{10^6},\quad\nu_0=0,\quad
  C_0=\frac{797830}{10^9},
\]
\[
  t_A=\frac{4174739}{10^7},\quad t_{B1}=\frac{666112}{10^7},\quad t_{B2}=\frac{2905759}{10^7},
\]
the six triples $(\nu_\rho,x_\rho,y_\rho)$ of \cref{tab:nwf-triples}, and
\[
  \kappa=(\cw-t_0)\,\alpha_Ac_s=\frac{1161994752246064071}{5\cdot10^{20}}\approx0.0023240 .
\]

\begin{table}[ht]
  \centering\small
  \renewcommand{\arraystretch}{1.3}
  \begin{tabular}{@{}c*{6}{c}@{}}
    \toprule
    $\rho$ & $1$ & $2$ & $3$ & $4$ & $5$ & $6$\\
    \midrule
    $10^9\nu_\rho$ & $138322$ & $53195$ & $114711$ & $87027$ & $111819$ & $89106$\\
    $600\,x_\rho$ & $221$ & $233$ & $245$ & $245$ & $257$ & $269$\\
    $600\,y_\rho$ & $184$ & $196$ & $208$ & $221$ & $233$ & $245$\\
    \bottomrule
  \end{tabular}
  \caption{The triples $(\nu_\rho,x_\rho,y_\rho)$ of the continuous witness.}
  \label{tab:nwf-triples}
\end{table}

Define $u_B:[0,1]\to\R$ by
\[
  u_B(t)=\begin{cases}
    \alpha_B\chi, & 0\le t\le t_{B1},\\
    C_0-\kappa\bigl(-\ln(1-t)\bigr), & t_{B1}<t<t_{B2},\\
    0, & t_{B2}\le t\le1 .
  \end{cases}
\]
The middle branch is decreasing, and by \cref{clem:tail}(b) below it lies in $[0,\alpha_B\chi]$ on
$[t_{B1},t_{B2}]$; hence $u_B$ is nonincreasing with $0\le u_B\le\alpha_B\chi$. The choice of the
middle branch is explained in \cref{lem:Pcont}(ii).

\emph{The certificate $\cD_N$.} Let $N\ge1300$, $K=\lfloor t_AN\rfloor$ and $\vartheta=t_AN-K\in[0,1)$.
Take $\alpha_A,\alpha_B,\nu_0$ as above, $R=6$,
\[
  m_\rho=\lfloor y_\rho N\rfloor,\qquad k_\rho=\lfloor x_\rho N\rfloor,\qquad
  \underline c_\rho=c_N(m_\rho,k_\rho),
\]
and, for $0\le k<N$,
\[
  u_A[k]=\begin{cases}\alpha_Ac_s,&k<K,\\ \vartheta\,\alpha_Ac_s,&k=K,\\ 0,&k>K,\end{cases}\qquad
  u_B[k]=u_B\Bigl(\frac{k+1}N\Bigr).
\]
Since $184/600\le x_\rho,y_\rho\le269/600$ and $N\ge1300$, we have $398\le m_\rho,k_\rho<N$, and
$K<N$; so $\cD_N$ is a dual certificate in the sense of \cref{def:cert}.

\emph{The continuous limit.} With $c(x,y)=1-(1-x)^{1/y}$, put
\begin{align*}
  C_{B,\infty}&=(\alpha_A+\alpha_B)g_t-(1-\cw)\,\alpha_Ac_s\bigl(-\ln(1-t_A)\bigr),\\
  \mathrm{Const}_\infty&=\sum_\rho\nu_\rho(1-x_\rho)\delta-\Hc\int_0^1u_B(t)\,dt,\\
  P(t)&=-\Bigl((\alpha_A+\alpha_B)\Lf+\sum_\rho\nu_\rho\Bigr)t+\sum_\rho\nu_\rho\,c(x_\rho,y_\rho)\min(t,y_\rho)\\
  &\quad+\kappa\int_0^t-\ln\bigl(1-\min(v,t_A)\bigr)\,dv+\int_0^tu_B(v)\,dv\qquad(0\le t\le1),
\end{align*}
and
\[
  E_B=\alpha_B\chi,\qquad
  E_{\mathrm{nwf}}=\sum_\rho\nu_\rho\Bigl[c(x_\rho,y_\rho)+\min\bigl(1,1-x_\rho+\tfrac1{1300}\bigr)^{1/y_\rho-1}\Bigr].
\]
These are the limits as $N\to\infty$ of $C_B$, $\mathrm{Const}$ and $S_{\lceil tN\rceil-1}$ for $\cD_N$,
and $E_B$, $E_{\mathrm{nwf}}$ bound the discretisation errors.

\begin{lemma}[discretisation]\label{lem:discretise}
  For every $N\ge1300$ the derived quantities of $\cD_N$ satisfy
  \[
    C_B\ge C_{B,\infty},\qquad\mathrm{Const}\ge\mathrm{Const}_\infty,\qquad
    S_s\ge P\Bigl(\frac{s+1}N\Bigr)-\frac{E_B+E_{\mathrm{nwf}}}N\quad(0\le s<N).
  \]
\end{lemma}

\begin{proof}
  \emph{$C_B$.} The function $1/(1-v)$ is increasing, so a left Riemann sum underestimates its
  integral: $\frac1{N-k}=\frac1N\cdot\frac1{1-k/N}\le\int_{k/N}^{(k+1)/N}\frac{dv}{1-v}$ for $k<K$, and
  $\frac\vartheta{N-K}\le\int_{K/N}^{t_A}\frac{dv}{1-v}$. Summing,
  $\sum_k\frac{u_A[k]}{N-k}\le\alpha_Ac_s\int_0^{t_A}\frac{dv}{1-v}=\alpha_Ac_s\bigl(-\ln(1-t_A)\bigr)$.

  \emph{$\mathrm{Const}$.} We have $1-k_\rho/N\ge1-x_\rho$, and since $u_B$ is nonincreasing, a right
  Riemann sum underestimates its integral: $\frac1N\sum_{k<N}u_B(\frac{k+1}N)\le\int_0^1u_B$.

  \emph{$S_s$.} Fix $s$ and put $t=(s+1)/N$. Since $\nu_0=0$, the definition of $W_j$ gives
  \[
    S_s=-\Bigl((\alpha_A+\alpha_B)\Lf+\sum_\rho\nu_\rho\Bigr)t+\mathrm{NWF}_s+A_s+B_s,
  \]
  where
  \[
    \mathrm{NWF}_s=\sum_\rho\nu_\rho\,\underline c_\rho\min\Bigl(t,\frac{m_\rho}N\Bigr),\quad
    A_s=\frac{\cw-t_0}N\sum_{j\le s}\sum_{k\le j}\frac{u_A[k]}{N-k},\quad
    B_s=\frac1N\sum_{j\le s}u_B\Bigl(\frac{j+1}N\Bigr).
  \]
  The linear term agrees with that of $P(t)$. We compare the other three terms with the
  corresponding terms of $P(t)$.

  \emph{(i) $A_s$, no error.} Exchanging the sums,
  \[
    A_s=\frac{\cw-t_0}N\sum_{k\le s}(s+1-k)\frac{u_A[k]}{N-k}=\frac\kappa N\sum_{k\le\min(s,K)}w_k\,g(k/N),
  \]
  where $g(v)=\frac{t-v}{1-v}$, $w_k=1$ for $k<K$ and $w_K=\vartheta$. On the other hand, writing
  $-\ln(1-\min(v,t_A))=\int_0^{\min(v,t_A)}\frac{dz}{1-z}$ and using Fubini,
  \[
    \kappa\int_0^t-\ln\bigl(1-\min(v,t_A)\bigr)\,dv=\kappa\int_0^{\min(t,t_A)}g(z)\,dz .
  \]
  As $g'(z)=-(1-t)/(1-z)^2\le0$, a left Riemann sum overestimates this integral. If $s<K$ then
  $t\le K/N\le t_A$ and the cells $[k/N,(k+1)/N]$, $k\le s$, cover $[0,t]$; if $s\ge K$ then
  $t>t_A$ and the cells $k<K$ together with $[K/N,t_A]$, of length $\vartheta/N$, cover $[0,t_A]$. In
  both cases $A_s\ge\kappa\int_0^{\min(t,t_A)}g$.

  \emph{(ii) $B_s$.} Since $u_B$ is nonincreasing and $0\le u_B\le\alpha_B\chi$,
  \begin{align*}
    \int_0^tu_B-B_s&=\sum_{j\le s}\int_{j/N}^{(j+1)/N}\Bigl(u_B(v)-u_B\bigl(\tfrac{j+1}N\bigr)\Bigr)dv\\
    &\le\frac1N\sum_{j\le s}\Bigl(u_B\bigl(\tfrac jN\bigr)-u_B\bigl(\tfrac{j+1}N\bigr)\Bigr)\le\frac{u_B(0)}N=\frac{E_B}N .
  \end{align*}

  \emph{(iii) $\mathrm{NWF}_s$.} Fix $\rho$ and write $x=x_\rho$, $y=y_\rho$, $x'=k_\rho/N\in(x-\frac1N,x]$,
  $y'=m_\rho/N\in(y-\frac1N,y]$, so that $\underline c_\rho=1-(1-x')^{1/y'}$. As $y'\le y$ and
  $0<1-x'<1$, we have $(1-x')^{1/y'}\le(1-x')^{1/y}$. The function $z\mapsto z^{1/y}$ has derivative
  $\frac1yz^{1/y-1}$, which is increasing since $1/y>2$; by the mean value theorem on
  $[1-x,1-x']$, an interval of length less than $1/N$ contained in $[0,\min(1,1-x+\frac1{1300})]$,
  \[
    c(x,y)-\underline c_\rho\ \le\ (1-x')^{1/y}-(1-x)^{1/y}\ \le\ \frac1{Ny}\min\bigl(1,1-x+\tfrac1{1300}\bigr)^{1/y-1}.
  \]
  Now
  \[
    c(x,y)\min(t,y)-\underline c_\rho\min(t,y')=c(x,y)\bigl(\min(t,y)-\min(t,y')\bigr)+\bigl(c(x,y)-\underline c_\rho\bigr)\min(t,y').
  \]
  The first term is at most $c(x,y)/N$ because $0\le y-y'<1/N$. The second is at most
  $\frac1N\min(1,1-x+\frac1{1300})^{1/y-1}$, because $0\le\min(t,y')\le y$ (if
  $c(x,y)-\underline c_\rho<0$ it is negative). Multiplying by $\nu_\rho$ and summing over $\rho$
  gives $\mathrm{NWF}_s\ge\sum_\rho\nu_\rho c(x_\rho,y_\rho)\min(t,y_\rho)-E_{\mathrm{nwf}}/N$.

  Adding (i)--(iii) to the linear term proves the bound for $S_s$.
\end{proof}

The minimum of $P$ is reduced to finitely many evaluations as follows.

\begin{lemma}\label{lem:Pcont}
  The points $0<t_{B1}<t_{B2}<y_1<\dots<y_6<t_A<1$ divide $[0,1]$ into ten intervals. $P$ is
  continuous on $[0,1]$, and on each of the ten closed intervals it is
  \begin{enumerate}[label=\textup{(\roman*)}]
    \item strictly convex, if the interval is $[0,t_{B1}]$ or lies in $[t_{B2},t_A]$;
    \item affine, if the interval is $[t_{B1},t_{B2}]$ or $[t_A,1]$.
  \end{enumerate}
  On each interval of type (i), $P'(t)=a+\kappa(-\ln(1-t))$ for a constant $a$, so the minimum of
  $P$ over that interval is attained at an endpoint or at $t=1-e^{a/\kappa}$. Consequently
  $\min_{[0,1]}P$ is the least of at most $19$ explicit values of $P$.
\end{lemma}

\begin{proof}
  On the interior of each interval the derivative is
  \[
    P'(t)=-\Bigl((\alpha_A+\alpha_B)\Lf+\sum_\rho\nu_\rho\Bigr)+\sum_{\rho:\,t<y_\rho}\nu_\rho\,c(x_\rho,y_\rho)
      +\kappa\bigl(-\ln(1-\min(t,t_A))\bigr)+u_B(t),
  \]
  and the sum over $\rho$ is constant on each interval. On $[0,t_{B1}]$ and on the intervals in
  $[t_{B2},t_A]$, $u_B$ is constant and $t<t_A$, so $P''(t)=\kappa/(1-t)>0$. On $(t_{B1},t_{B2})$ the
  terms $\kappa(-\ln(1-t))$ and $u_B(t)=C_0-\kappa(-\ln(1-t))$ cancel, and on $(t_A,1)$ every term is
  constant; so $P'$ is constant there. The rest is elementary: a strictly convex function on an
  interval attains its minimum at an endpoint or at the unique zero of its derivative.
\end{proof}

\begin{complemma}\label{clem:tail}
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item $C_{B,\infty}>0$;
    \item $C_0-\kappa\bigl(-\ln(1-t_{B1})\bigr)\le\alpha_B\chi$ and $C_0-\kappa\bigl(-\ln(1-t_{B2})\bigr)\ge0$;
    \item $\mathrm{Const}_\infty+\Hmax\Bigl(\min_{[0,1]}P-\dfrac{E_B+E_{\mathrm{nwf}}}{1300}\Bigr)>0$.
  \end{enumerate}
\end{complemma}

All quantities in \cref{clem:tail} are explicit: $\int_0^1u_B$ and the integrals in $P$ have closed
forms in terms of $\ln$ (for instance $\int(-\ln(1-t))\,dt=(1-t)\ln(1-t)+t$), and by
\cref{lem:Pcont} the minimum of $P$ is the least of finitely many explicit values. The inequalities are checked
with interval arithmetic (\cref{sec:verification}). For orientation, the numerical values are
\begin{gather*}
  C_{B,\infty}\approx2.19\cdot10^{-9},\qquad \mathrm{Const}_\infty\approx7.3102\cdot10^{-6},\qquad
  \min_{[0,1]}P\approx-5.6426\cdot10^{-6},\\
  E_B\approx6.376\cdot10^{-4},\qquad E_{\mathrm{nwf}}\approx6.888\cdot10^{-4},
\end{gather*}
the left-hand side of (c) is about $9.12\cdot10^{-7}$, and the two sides of (b) differ by about
$1.2\cdot10^{-9}$ and $3.0\cdot10^{-10}$ respectively. The minimum of $P$ is attained just below
$t_A$.

\begin{proposition}\label{prop:tail}
  Assume \cref{clem:tail}. For every $N\ge1300$ the certificate $\cD_N$ satisfies~\eqref{eq:cert-ok};
  hence $\cP_N=\emptyset$.
\end{proposition}

\begin{proof}
  By \cref{clem:tail}(b), $u_B$ takes values in $[0,\alpha_B\chi]$, so $\cD_N$ is a dual certificate.
  By \cref{lem:discretise} and \cref{clem:tail}(a), $C_B\ge C_{B,\infty}>0$. Since $P(0)=0$ we have
  $\min_{[0,1]}P\le0$, so \cref{lem:discretise} and $N\ge1300$ give
  \[
    M=\min\Bigl(0,\min_sS_s\Bigr)\ \ge\ \min_{[0,1]}P-\frac{E_B+E_{\mathrm{nwf}}}{1300}.
  \]
  Together with $\mathrm{Const}\ge\mathrm{Const}_\infty$ and $\Hmax>0$, \cref{clem:tail}(c) gives
  $\mathrm{Const}+\Hmax M>0$. Now apply \cref{lem:weak-duality}.
\end{proof}

\begin{remark}
  In the witness the constraint \emph{sumA} receives most of the weight ($\alpha_A\approx0.965$); the
  multipliers $u_A$ of the fibre inequalities are saturated up to the point $t_A\approx0.4175$ of
  the random order; and only six random-subset inequalities, with $m/N$ and $k/N$ between $0.3$
  and $0.45$, are used. The middle branch of $u_B$ is chosen so that $P$ is affine on
  $[t_{B1},t_{B2}]$.
\end{remark}

\section{Proof of the main theorem}\label{sec:proof}

\begin{proof}[Proof of \cref{thm:main}]
  Identify the members of $\cF$ with their indicator vectors, so that $\cF\subseteq\{0,1\}^n$ is
  union-closed with $|\cF|\ge2$, and the frequency of $i$ is $p_i=\Pr[A_i=1]$ for $A\sim\Unif(\cF)$.
  Suppose, for contradiction, that $p_i\le\plim=19159/50000$ for every $i\in[n]$. We use the
  computational lemmas \cref{clem:F,clem:certs,clem:finiteN,clem:tail}.

  Run the threshold greedy procedure of \cref{sec:active} with $\delta=3/10$, and let $N$ be the
  number of coordinates it selects. By \cref{lem:N0}, $N\ge1$. By \cref{cor:PN}, the polyhedron $\cP_N$
  of \cref{def:PN} is nonempty. On the other hand, if $N\le1299$ then \cref{clem:finiteN} provides a
  dual certificate satisfying~\eqref{eq:cert-ok}, and if $N\ge1300$ then \cref{prop:tail} does; in
  either case $\cP_N=\emptyset$ by \cref{lem:weak-duality}. This contradiction shows that some
  $p_i>\plim$.
\end{proof}

The hypothesis we refute is the non-strict inequality $p_i\le\plim$ for all $i$, and it leads to a
strict contradiction ($0\ge g_t>0$ in \cref{lem:N0}, $0\ge\mathrm{Const}+\Hmax M>0$ in
\cref{lem:weak-duality}); this is why the conclusion is the strict inequality $\max_ip_i>\plim$.

\subsection*{Degenerate cases}
For the reader's convenience we note how the boundary cases are covered by the general argument;
none of them needs separate treatment.
\begin{itemize}
  \item \emph{Small families.} If $|\cF|=2$, say $\cF=\{a,b\}$ with $a\ne b$, then union-closedness forces
  $a\vee b\in\{a,b\}$, so one of them contains the other, and every coordinate where they differ has
  frequency $1/2$. The general argument applies as well: $H(A)=1>0$ is all that \cref{lem:N0} uses.
  \item \emph{Constant coordinates.} A coordinate with $p_i=0$ has $H(A_i)=0\le\delta$, so it is never
  selected by the greedy procedure and lies in $\bar T$. A coordinate with $p_i=1$ is excluded by the
  hypothesis $p_i\le\plim$; in \cref{thm:weighted}, where no such hypothesis is made, conditional
  probabilities equal to $0$ or $1$ are harmless because $h(0)=h(1)=0$ and $K_2$ vanishes on the
  boundary of the square (\cref{lem:K2-series}).
  \item \emph{Empty remainder.} If $\bar T=\emptyset$ then $B=0$; the tail sum~\eqref{eq:tail-sum} is
  empty, and in the proof of \cref{thm:fibre} the terms indexed by $\bar T$ are absent.
  \item \emph{Trivial fibres.} A fibre $\cF_a$ in the proof of \cref{thm:fibre} may consist of a single
  vector. \Cref{thm:weighted} holds for it trivially, both sides being $0$.
  \item \emph{$N=1$.} The rows \emph{mono} and \emph{nwf} of \cref{tab:PN} are then empty, every
  certificate has $R=0$, and the summation by parts in \cref{lem:weak-duality} has the single term
  $\Delta_0S_0$.
\end{itemize}

\section{The computer-assisted steps}\label{sec:verification}

\subsection{What is computed}
Apart from the single evaluation $h(\plim)<\Hmax$ used in \cref{lem:basic-constraints}, the proof
uses exactly four computational lemmas:
\begin{enumerate}[label=\textup{(\arabic*)}]
  \item \cref{clem:F}: $F_{\mathrm w}\ge0$ on $[0,1]^2$; the computation covers the square
  $[10^{-4},1-10^{-4}]^2$, and the rest is \cref{prop:F-boundary}, which uses three numerical
  constants;
  \item \cref{clem:certs}: eight $45\times45$ matrices are positive semidefinite, eight vectors are
  nonnegative, and the eight functions $G_{1,r},G_{2,r}$ are nonnegative on $[0,1]^2$;
  \item \cref{clem:finiteN}: $1299$ rational dual certificates satisfy~\eqref{eq:cert-ok};
  \item \cref{clem:tail}: four inequalities between explicit real numbers.
\end{enumerate}
All parameters and data are exact rationals: the constants of Appendix~\ref{app:constants}, the grid points,
and the certificate data. (The matrices and vectors of the certificates are stored as binary
floating-point numbers, which are dyadic rationals and are used exactly.) Items~(1), (2) and~(4)
involve logarithms and are checked in ball arithmetic with the Arb library~\cite{Arb}, through
its Python interface~\cite{PythonFlint}, at a working precision of $128$ to $300$ bits: every real
number is enclosed in an interval with rational endpoints, every operation returns an enclosure
of the exact result, and an inequality is accepted only if it holds for the enclosures. Item~(3) is
checked in exact rational arithmetic.

\subsection{Positivity of \texorpdfstring{$F_{\mathrm w}$}{F\_w}}
By symmetry it suffices to treat $x\le y$. We verify $F_{\mathrm w}>0$ on the slightly larger
triangle $\{a\le x\le y\le1-a\}$ with $a=9.5\cdot10^{-5}$. In the coordinates $(x,d)$ with $d=y-x\ge0$
one has $\max(x,y)=y$, so $F_{\mathrm w}$ is smooth on every box. For a box with centre $m$ we use the
centred form
\[
  F_{\mathrm w}(\text{box})\ \subseteq\ F_{\mathrm w}(m)+\nabla F_{\mathrm w}(\text{box})\cdot(\text{box}-m),
\]
where the gradient is enclosed by evaluating the closed-form partial derivatives in ball
arithmetic. A box is accepted if the lower endpoint of the enclosure is positive and is bisected
otherwise. The procedure terminates with $116\,284$ accepted boxes (maximal depth $17$). The three
constants in the proof of \cref{prop:F-boundary} are checked in the same way.

The margin is small, because $\cw$ is within $10^{-9}$ of the diagonal optimum
(\cref{rem:diagonal}). As a control, the same procedure fails when $\cw$ is increased by $10^{-9}$.

\subsection{The certificates}

\emph{Matrix conditions.} Symmetry of $P_r,S_r$ and nonnegativity of $w_r,v_r$ are checked exactly.
For positive semidefiniteness, the zero rows and columns are removed (a positive semidefinite matrix
with a zero diagonal entry has a zero row and column, and conversely removing zero rows and columns
does not affect semidefiniteness); the remaining principal submatrix is shown to be positive definite
by a Cholesky factorisation in ball arithmetic in which every pivot is certified positive. The
smallest pivot is about $1.8\cdot10^{-10}$.

\emph{Pointwise inequalities.} All eight functions are symmetric, so it suffices to treat $x\le y$. The
grid divides this triangle into $990$ cell pairs $[g_i,g_{i+1}]\times[g_j,g_{j+1}]$, $i\le j$; on each
of them every function is smooth, except that on the cells $i=0$ and $j=43$ the functions $h$ and
$s$ have infinite derivatives at $x=0$, resp.\ $y=1$. We distinguish three kinds of cell pairs.
\begin{itemize}
  \item \emph{Interior} ($1\le i\le j\le42$; $903$ pairs). As for $F_{\mathrm w}$, with the centred form
  and gradients computed by forward-mode automatic differentiation in ball arithmetic; on diagonal
  cells we use the coordinates $(x,y-x)$. In total about $3.3\cdot10^7$ boxes are accepted.
  \item \emph{Edge strips} ($i=0<j$ or $i<j=43$; $85$ pairs). Near $x=0$ we use
  $s=\sqrt{h(x)/h(g_1)}$ as the variable, in which the basis functions $\elin,\epsd$ are polynomials of degree at most two, and enclose the
  dependence on $x$ without derivatives. Near $y=1$, with $v=1-y$, each function is written exactly
  as $c(x)+\sum_ka_k(x)f_k(v)$, where the $f_k$ are among $h(v),\,v,\,vh(v),\,h(\beta v),\,h((1-x)v)$
  with constants $\beta\in(0,1]$; all $f_k$ are nonnegative and increasing on $[0,1-g_{43}]$, so
  the function is at least $c(x)+\sum_k\min(0,a_k(x))f_k(1-g_{43})$, and $c(x)$ is bounded below by a
  centred form.
  \item \emph{Diagonal corners} ($i=j=0$ and $i=j=43$). Here the elementary inequalities of
  \cref{lem:entropy-elementary} below bound each function from below by a polynomial of degree at
  most two in each of two auxiliary variables $\tau,\sigma\in[0,1]$, built from $h(x)$ and $h(y)$
  (from $h(1-x)$ and $h(1-y)$ at the corner $(1,1)$). The coefficients of this polynomial are enclosed rigorously; its
  terms of order $0$ and $1$ vanish or are nonnegative, and the remaining part has the form
  $\sigma^2\psi(\tau,\sigma)$ with $\psi>0$ on $[0,1]^2$, which is verified by interval bisection.
\end{itemize}
In every case a box is bisected, along the coordinate contributing the larger error, until its
enclosure is nonnegative; no box remains undecided. As controls, the verification fails when $\Lf$ is
replaced by $0.7\Lf$, or $\lambda$ by $0.83$.

\begin{lemma}\label{lem:entropy-elementary}
  For $a,b,v,v_1\in(0,1)$ and $c\in[0,1]$:
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item $h(a+b)\ge h(a)+h(b)-(a+b)\,h\bigl(\frac a{a+b}\bigr)-\dfrac{ab}{(1-a-b)\ln2}$ if $a+b<1$;
    \item $h(cv)\ge c\,h(v)$, and $h(cv)\le h(v)$ if $v\le1/2$;
    \item $v\le h(v)/\log_2(1/v_1)$ and $vh(v)\le v_1h(v)$ if $v\le v_1$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (a) Work in nats and let $u(z)=-(1-z)\ln(1-z)$. The terms $-z\ln z$ in
  $h(a+b)-h(a)-h(b)+(a+b)h(\frac a{a+b})$ cancel exactly, so this expression equals
  $(u(a+b)-u(a)-u(b))/\ln2$. Since $u(0)=0$ and $u''(z)=-1/(1-z)$,
  \[
    u(a)+u(b)-u(a+b)=\int_0^a\!\!\int_0^b\frac{ds\,dt}{1-s-t}\ \le\ \frac{ab}{1-a-b}.
  \]
  (b) $h$ is concave with $h(0)=0$, and increasing on $[0,1/2]$. (c) $h(v)\ge v\log_2(1/v)\ge
  v\log_2(1/v_1)$, and $vh(v)\le v_1h(v)$ trivially.
\end{proof}

\subsection{The dual certificates}

\emph{Finitely many $N$.} For each $1\le N\le1299$ the certificate of \cref{clem:finiteN} is a list of
rationals, and the conditions of \cref{def:cert,lem:weak-duality} are checked in exact rational
arithmetic: the weights $1/(N-k)$ are rational, $M$ is a minimum of finitely many rationals, and the
conditions $\underline c_\rho\le c_N(m_\rho,k_\rho)$ are checked through the integer powers of
\cref{rem:integer-power}. The certificates were found as follows: for $1202$ values of $N$ the
construction of $\cD_N$ in \cref{subsec:tail}, applied to that $N$ and with its entries rounded to
rationals, already satisfies~\eqref{eq:cert-ok}; for the remaining $97$ values a
solution of the linear program dual to $\cP_N$ was computed numerically and rounded to rationals. The
linear programming solver is not trusted; only its rounded output is checked. The smallest value of
$\mathrm{Const}+\Hmax M$ over $1\le N\le1299$ is about $2\cdot10^{-8}$.

\emph{Large $N$.} The inequalities of \cref{clem:tail} are evaluated in ball arithmetic using the closed
forms of the integrals. For the minimum of $P$ we use \cref{lem:Pcont} in the following form: on an
interval $[a,b]$ where $P$ is convex, for any $s\in[a,b]$,
\[
  P(t)\ \ge\ P(s)+P'(s)(t-s)\ \ge\ P(s)+\min\bigl(P'(s)(a-s),\,P'(s)(b-s)\bigr)\qquad(t\in[a,b]),
\]
so it suffices to evaluate $P$ and $P'$ at a point $s$ close to the stationary point; $s$ itself is
found by floating-point bisection and need not be exact. On the two intervals where $P$ is affine,
the endpoints suffice. This gives $\min_{[0,1]}P\ge-5.64261\cdot10^{-6}$, and the left-hand side of
\cref{clem:tail}(c) is at least $9.12\cdot10^{-7}$. As a further check, the certificates $\cD_N$ were
evaluated directly for a sample of $N$ between $1301$ and $20000$, with margins between
$1.7\cdot10^{-6}$ and $1.9\cdot10^{-6}$.

\subsection{Independent checks}
The computations were carried out by two independent implementations: the programs with which
the certificates were originally found and verified, and a separate verification in Arb written
from the mathematical statements of this paper (that is, from the definitions of $F_{\mathrm w}$,
$G_{1,r}$, $G_{2,r}$, $\cD_N$ and $P$ given here), which is the one described above. In addition,
the complete argument of this paper, including the four computational lemmas, has been checked in the
Lean proof assistant~\cite{Lean4,Mathlib}. The programs and data are available
(Appendix~\ref{app:data}).

\section{Discussion}\label{sec:discussion}

\subsection{Where the argument is tight}

Three places in the proof leave very little room.
\begin{itemize}[leftmargin=*]
  \item \emph{The weighted inequality.} The constant $\cw$ lies about $10^{-9}$ below the diagonal
  optimum $\cstar$ (\cref{rem:diagonal}), and the computation of \cref{clem:F} fails when $\cw$ is
  increased by $10^{-9}$ (\cref{sec:verification}). Nothing is gained by improving \cref{thm:weighted}
  within the present couplings: its value is already the single-letter limit.
  \item \emph{The per-step loss.} The certificates bound the loss of a single step by $\Lf H(\mu)$
  with $\Lf\approx6.6\cdot10^{-4}$ (\cref{lem:lift}). Every unit of entropy in the active set costs this
  much, and the gains $c_s\bar q$, $\chi\bar r$ and $g_tB$ in \cref{lem:sumAB} have to pay for it.
  \item \emph{The dual certificates.} The smallest margin of the rational certificates for
  $N\le1299$ is about $2\cdot10^{-8}$. In the tail, \cref{clem:tail}(c) holds with margin about
  $9.12\cdot10^{-7}$, and the two inequalities of \cref{clem:tail}(b) with margins about
  $1.2\cdot10^{-9}$ and $3.0\cdot10^{-10}$ (\cref{subsec:tail}).
\end{itemize}
We have not determined how much larger $\plim$ could be taken with the present parameters
$\lambda,\theta,\delta,t_0,\Hc$ and the present grid of $45$ points, and we make no claim that these
parameters are optimal. Each of them enters through a trade-off that is visible in \cref{tab:PN}.
For example, a smaller $t_0$ increases the coefficient $\cw-t_0$ of the fibre inequality but enlarges
the support of $\psi$, on which the certificate $\crtcs$ has to produce the gain $c_s\Psi(\mu)$.
Similarly, a larger $\delta$ strengthens the constraint $\bh\ge\delta$ and the random-subset
inequality, but (B3) must then hold for laws of larger entropy, which lowers the gain $g_t$ that the
certificate $\crtgt$ can provide.

\subsection{A barrier for the inputs}

Quantavane~\cite{Quantavane2026} observes that the product measure $\mathrm{Bern}(p)^{\otimes n}$
satisfies every input of the method of~\cite{SadhuUrsin2026} and of its own refinement when
$p\ge\cstar+1.205\cdot10^{-3}$. Hence no argument built only on those inputs can go beyond that value.

The same reasoning applies to the present argument. The hypothesis that $\cF$ is union-closed enters
in two places only: in the surplus inequality \cref{lem:surplus-sum} along every order, and in the
weighted inequality \cref{thm:weighted} for every fibre. Everything else uses only general
properties of entropy. Under $\mathrm{Bern}(p)^{\otimes n}$ every step law is the point mass
$\delta_p$, every self-coupling is $\delta_{(p,p)}$, and every fibre is again a product measure.
So the conclusion of \cref{thm:weighted} holds for every fibre exactly when $p\ge\cw$, and
the inequality of \cref{lem:surplus-sum} holds exactly when
\[
  \lambda\,h(2p-p^2)+(1-\lambda)\,h\bigl(\theta p+(1-\theta)(2p-p^2)\bigr)\ \le\ h(p).
\]
For $\lambda=209/250$, $\theta=4/25$ and $\cw\le p\le1/2$ this holds exactly when $p\ge p_0=0.3843528\ldots
=\cstar+1.468\cdot10^{-3}$. Therefore no improvement of the certificates or of the linear system
alone, with these two couplings and parameters, can prove a constant above $p_0$. Our constant
$\cstar+2.947\cdot10^{-4}$ uses about a fifth of the room between $\cstar$ and $p_0$. Moving past
$p_0$, or past the barrier of~\cite{Quantavane2026}, requires an input that product measures
violate, that is, a further consequence of union-closedness. The bounds claimed in~\cite{Peng2026}
and~\cite{Astronage2026} lie above both $p_0$ and the barrier $\cstar+1.205\cdot10^{-3}\approx0.38409$
of~\cite{Quantavane2026}, so they are out of reach of the inputs considered here. We have not
examined which inputs they use.

\subsection{Open problems}

\begin{enumerate}[label=(\arabic*)]
  \item Close the gap between our constant and the barrier $p_0$. The constraints of \cref{tab:PN}
  use only uniformly random orders of the active set and discard the order of the suffix through the
  truncation at $t_0$ (\cref{rem:fibre}). Finer statistics of the step laws, and the estimates for
  high- and low-entropy coordinates of~\cite{Quantavane2026}, are natural candidates.
  \item Find an input that excludes product measures. Moffat~\cite[Section~7]{Moffat2026} suggests
  using the closure hypothesis through the divergence term in
  $H(A\cup B)\le\log_2|\cF|-D\bigl(\mathrm{law}(A\cup B)\,\big\|\,\Unif(\cF)\bigr)$, which Gilmer's
  inequality discards. We do not know how to combine such a term with the step-by-step analysis.
  \item Verify independently the larger bounds announced in~\cite{Quantavane2026,Peng2026,Astronage2026},
  none of which is refereed.
  \item Prove Frankl's conjecture, $c_{\mathrm{UC}}=1/2$. The barriers above show that the entropy
  arguments discussed here, in their present form, stop far below $1/2$.
\end{enumerate}

\appendix
\section{Constants}\label{app:constants}

All parameters are exact rationals; they are the values used in the certificate data
(Appendix~\ref{app:data}).

\begin{center}\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lll>{\raggedright\arraybackslash}p{0.3\textwidth}@{}}
  \toprule
  symbol & exact value & decimal & role \\
  \midrule
  $\thw$ & $5302282237/50000000000$ & $0.10604564474$ & coupling parameter, \cref{thm:weighted}\\
  $\cw$ & $382885259/1000000000$ & $0.382885259$ & constant of \cref{thm:weighted}\\
  $\lamw$ & $500000000/617114741$ & $0.81022209\ldots$ & $=1/(2(1-\cw))$\\
  $\plim$ & $19159/50000$ & $0.38318$ & target bound\\
  $\Hmax$ & $480129/500000$ & $0.960258$ & rational upper bound for $h(\plim)=0.96025702\ldots$\\
  $\lambda$ & $209/250$ & $0.836$ & weight of the independent coupling\\
  $\theta$ & $4/25$ & $0.16$ & parameter of $\mix(\theta)$\\
  $t_0$ & $83/250$ & $0.332$ & truncation in \cref{thm:fibre}\\
  $\delta$ & $3/10$ & $0.3$ & greedy threshold\\
  $\Hc$ & $21/25$ & $0.84$ & high-entropy threshold\\
  $\Lf$ & $33083/50000000$ & $0.00066166$ & certificate $\crtL$\\
  $c_s$ & $94691/2000000$ & $0.0473455$ & certificate $\crtcs$\\
  $g_t$ & $152303/10000000$ & $0.0152303$ & certificate $\crtgt$\\
  $\chi$ & $36061/2000000$ & $0.0180305$ & certificate $\crtchi$\\
  $N_0$ & $1300$ & & start of the analytic tail\\
  \bottomrule
\end{tabular}
\end{center}

\subsection*{Grid}
The $45$ grid points $0=g_0<g_1<\dots<g_{44}=1$ are
\begin{gather*}
0,\ \tfrac{1}{500},\ \tfrac{1}{100},\ \tfrac{3}{100},\ \tfrac{3}{50},\ \tfrac{9}{100},\ \tfrac{23}{200},\
\tfrac{29}{200},\ \tfrac{9}{50},\ \tfrac{43}{200},\ \tfrac{49}{200},\ \tfrac{27}{100},\ \tfrac{143}{500},\
\tfrac{587}{2000},\ \tfrac{301}{1000},\\
\tfrac{617}{2000},\ \tfrac{79}{250},\ \tfrac{647}{2000},\ \tfrac{331}{1000},\ \tfrac{83}{250},\
\tfrac{677}{2000},\ \tfrac{173}{500},\ \tfrac{707}{2000},\ \tfrac{361}{1000},\ \tfrac{737}{2000},\
\tfrac{47}{125},\ \tfrac{767}{2000},\ \tfrac{391}{1000},\ \tfrac{797}{2000},\ \tfrac{203}{500},\\
\tfrac{52}{125},\ \tfrac{87}{200},\ \tfrac{23}{50},\ \tfrac{1}{2},\ \tfrac{27}{50},\ \tfrac{3}{5},\
\tfrac{17}{25},\ \tfrac{19}{25},\ \tfrac{21}{25},\ \tfrac{9}{10},\ \tfrac{19}{20},\ \tfrac{49}{50},\
\tfrac{199}{200},\ \tfrac{999}{1000},\ 1 .
\end{gather*}

\section{Elementary estimates near the boundary}\label{app:elementary}

In this appendix we prove \cref{clem:F} outside the square $[10^{-4},1-10^{-4}]^2$. Recall
$F_{\mathrm w}=\lamw K_2+(1-\lamw)h(r_{\thw})$ with $\lamw=500000000/617114741\approx0.81022$ and
$\thw\approx0.10605$; note $1-\lamw=117114741/617114741\approx0.18978$.

\begin{lemma}\label{lem:K2-bounds}
  For all $x,y\in(0,1)$,
  \begin{enumerate}[label=\textup{(\alph*)}]
    \item $K_2(x,y)\ge-(x+y)$;
    \item $0\le-K_2(x,y)\le(1-y)\,x\log_2(1/x)\le\min\Bigl(x\log_2(1/x),\ \dfrac{(1-x)(1-y)}{\ln2}\Bigr)$.
  \end{enumerate}
\end{lemma}

\begin{proof}
  (a) Put $s=u_0(x,y)$, so $1-s=(1-x)(1-y)$. As in the proof of~\eqref{eq:K2-closed}, the terms of the
  form $w\ln w$ with $w\in\{1-x,1-y,1-s\}$ cancel, and
  \[
    (\ln2)K_2(x,y)=-s\ln s+(1-y)\,x\ln x+(1-x)\,y\ln y .
  \]
  Using $s=(1-y)x+(1-x)y+xy$ this becomes
  \[
    (\ln2)K_2(x,y)=(1-y)\,x\ln\frac xs+(1-x)\,y\ln\frac ys-xy\ln s .
  \]
  Here $-xy\ln s>0$. Since $x\le s<x+y$, the logarithm $\ln(x/s)$ is nonpositive and greater than
  $\ln(x/(x+y))$; as $0<1-y<1$, it follows that $(1-y)x\ln(x/s)\ge x\ln(x/s)\ge x\ln(x/(x+y))$, and
  similarly for the second term. Hence
  \[
    (\ln2)K_2(x,y)\ \ge\ x\ln\frac x{x+y}+y\ln\frac y{x+y}=-(x+y)(\ln2)\,h\Bigl(\frac x{x+y}\Bigr)\ \ge\ -(x+y)\ln2 .
  \]

  (b) With $u=1-x$, $v=1-y$, \cref{lem:K2-series} gives
  $-(\ln2)K_2(x,y)=\sum_{m\ge2}(u-u^m)(v-v^m)/(m(m-1))$. Each term is nonnegative and
  $v-v^m\le v$, so by~\eqref{eq:series-sums}
  \[
    -(\ln2)K_2(x,y)\ \le\ v\sum_{m\ge2}\frac{u-u^m}{m(m-1)}=v\bigl(u-u-(1-u)\ln(1-u)\bigr)=v\,x\ln(1/x).
  \]
  Finally $v\le1$, and $x\ln(1/x)\le1-x$ because $\ln t\le t-1$ for $t=1/x$.
\end{proof}

We also use: $h(z)\ge z\log_2(1/z)$ and $h(z)=h(1-z)\ge(1-z)\log_2(1/(1-z))$ for $z\in(0,1)$; and
$t\mapsto t\log_2(1/t)$ is increasing on $(0,1/e]$. The numerical checks below use only the
following rational bounds:
\begin{enumerate}[label=\textup{(R\arabic*)}]
  \item $\log_21000>249/25$, since $1000^{25}>2^{249}$;
  \item $\log_2(10^4)<133/10$, since $10^{40}<2^{133}$;
  \item $1/\ln2<1443/1000$, since $\ln2=\sum_{k\ge1}1/(k2^k)$ exceeds its partial sum up to $k=10$,
  which is $0.69306\ldots>1000/1443$;
  \item $h(9999\cdot10^{-7})\ge9999\cdot10^{-7}\log_2\bigl(10^7/9999\bigr)>9999\cdot10^{-7}\cdot249/25$,
  by $h(z)\ge z\log_2(1/z)$, $10^7/9999>1000$ and~(R1).
\end{enumerate}
With these, each of the three cases below ends in an inequality between explicit rationals.

\begin{proposition}\label{prop:F-boundary}
  $F_{\mathrm w}(x,y)>0$ whenever $0<x\le y<1$ and $(x,y)\notin[10^{-4},1-10^{-4}]^2$.
\end{proposition}

\begin{proof}
  Write $s=u_0(x,y)$ and $r=r_{\thw}(x,y)=\thw y+(1-\thw)s$ (recall $x\le y$). Since $y\le s$ we
  have $y\le r\le s$. A point as in the statement has $x<10^{-4}$ or $y>1-10^{-4}$, so it lies in one of
  the following regions: if $y\ge1-10^{-3}$ in (E3); otherwise $x<10^{-4}$, and it lies in (E1) or (E2)
  according as $y\le10^{-3}$ or not.

  \emph{(E1) $0<x\le y\le10^{-3}$.} Then $y\le r\le s<2\cdot10^{-3}<1/2$, so
  $h(r)\ge h(y)\ge y\log_2(1/y)\ge y\log_2 1000$, and $K_2\ge-(x+y)\ge-2y$ by \cref{lem:K2-bounds}(a).
  Hence
  \[
    F_{\mathrm w}(x,y)\ \ge\ y\bigl[(1-\lamw)\log_21000-2\lamw\bigr]
      \ >\ y\Bigl[(1-\lamw)\frac{249}{25}-2\lamw\Bigr]\ >\ 0.2697\,y>0
  \]
  by~(R1).

  \emph{(E2) $0<x\le10^{-4}$, $10^{-3}<y<1-10^{-3}$.} Then $r\ge y>10^{-3}$, and
  $1-r=\thw(1-y)+(1-\thw)(1-s)\ge1-s=(1-x)(1-y)\ge(1-10^{-4})10^{-3}=9999\cdot10^{-7}$. By concavity
  and symmetry of $h$, $h(r)\ge\min\bigl(h(10^{-3}),h(9999\cdot10^{-7})\bigr)=h(9999\cdot10^{-7})$. By
  \cref{lem:K2-bounds}(b) and monotonicity of $t\log_2(1/t)$,
  $-K_2\le x\log_2(1/x)\le10^{-4}\log_2(10^4)$. Hence
  \[
    \begin{aligned}
    F_{\mathrm w}(x,y)\ &\ge\ (1-\lamw)\,h\bigl(9999\cdot10^{-7}\bigr)-\lamw\,10^{-4}\log_2(10^4)\\
      &>\ (1-\lamw)\cdot9999\cdot10^{-7}\cdot\frac{249}{25}-\lamw\cdot10^{-4}\cdot\frac{133}{10}
      \ >\ 8\cdot10^{-4}>0
    \end{aligned}
  \]
  by~(R4) and~(R2).

  \emph{(E3) $0<x\le y<1$, $v:=1-y\le10^{-3}$.} With $u=1-x$,
  $1-r=\thw v+(1-\thw)uv=v\bigl(\thw+(1-\thw)u\bigr)$, so $(1-\thw)uv\le1-r\le v\le10^{-3}$. Therefore
  \[
    h(r)\ \ge\ (1-r)\log_2\frac1{1-r}\ \ge\ (1-r)\log_21000\ \ge\ (1-\thw)\,uv\log_21000,
  \]
  while $-K_2\le uv/\ln2$ by \cref{lem:K2-bounds}(b). Hence
  \[
    \begin{aligned}
    F_{\mathrm w}(x,y)\ &\ge\ uv\Bigl[(1-\lamw)(1-\thw)\log_21000-\frac{\lamw}{\ln2}\Bigr]\\
      &>\ uv\Bigl[(1-\lamw)(1-\thw)\frac{249}{25}-\lamw\frac{1443}{1000}\Bigr]\ >\ 0.52\,uv>0
    \end{aligned}
  \]
  by~(R1) and~(R3). The exact values of the three brackets are $0.27084\ldots$,
  $0.0010881\ldots$ and $0.52181\ldots$. \qedhere
\end{proof}

\section{Data and code availability}\label{app:data}

All data and programs are available at
\begin{center}
  \url{https://github.com/qch7/union-closed-lean}.
\end{center}
The repository contains the certificate data of \cref{sec:certificates} and the dual certificates of
\cref{sec:infeasibility}, the programs that generate them, the programs that verify the computational
lemmas \cref{clem:F,clem:certs,clem:finiteN,clem:tail} as described in \cref{sec:verification}, and
the Lean formalisation of the whole argument.

The Lean formalisation was built in full, and its axioms were audited, at the commit
\begin{center}
  \url{https://github.com/qch7/union-closed-lean/commit/9733211a88d6276fc67aafc3920d93f5173f3634};
\end{center}
the record of that run is in the directory \texttt{verification/} of the repository. The statement proved
there is the non-strict form of \cref{thm:main}: every union-closed family of at least two subsets of
$\{1,\dots,n\}$ has an element in at least a $0.38318$ fraction of its members. The strict inequality
of \cref{thm:main} is proved in the text above.

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}